\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1in,includehead,headsep=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[pdfencoding=auto,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={When One Edge Hides in a Random Graph Union: Sharp Thresholds for Hypergraph Recovery, Sparse Sumsets, and Integer Tensor Networks},
  pdfauthor={Kevin Cui},pdfsubject={Random graphs, hypergraph recovery, sparse sumsets, and integer tensor networks},
  pdfkeywords={Random graph unions, hypergraph recovery, graph projections, entropy, sparse sumsets, integer tensor networks},pdflang={en-US}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\U}{\mathcal U}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}
\newcommand{\Pset}{\mathcal P}
\newcommand{\Rat}{\mathcal Q}
\newcommand{\eps}{\varepsilon}
\newcommand{\num}{\operatorname{num}}
\newcommand{\E}{\mathbb E}
\title[When one edge hides: hypergraph recovery and tensor networks]{When One Edge Hides in a Random Graph Union: Sharp Thresholds for Hypergraph Recovery, Sparse Sumsets, and Integer Tensor Networks}
\author{Kevin Cui}
\thanks{ORCID iD \href{https://orcid.org/0009-0000-7935-6525}{0009-0000-7935-6525}.}
\date{December 28, 2026}

\newcommand{\Ent}{\mathsf H}
\newcommand{\MI}{\mathsf I}
\newcommand{\KL}{\mathsf D}
\newcommand{\Prob}{\mathbb P}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Bell}{\operatorname{Bell}}
\newcommand{\ee}{\mathrm e}
\begin{document}
\begin{abstract}
Can adding a single edge to a sparse random union of copies of
a fixed graph $H$ be completely indistinguishable, across the
entire graph, from conditioning on its presence? We prove a
sharp total-variation threshold for this equivalence---governed
by both the maximum $2$-density $m_2(H)$ and a parity
obstruction from the degree gcd $g(H)$---so that attaching one
pendant edge to a $4$-cycle shifts the threshold exponent from
$1/2$ to $2/3$. The proof differentiates the Shannon entropy of
Poisson edge multiplicities and removes divisibility
obstructions via alternating cycles and randomized paths.
Applied to heterogeneous random hypergraphs observed through
graph projections, this proves the converse to Morgan and Guo's
partial recovery theorem in the strict regimes, determines the
second-largest-layer threshold off equality, identifies the
critical improvement boundary $c>(1-b)^D$, and gives exact
hard-core tree limiting risks and peeling bounds. Extending the
block-partition method yields dimension-free $O(k\log(2k))$
posterior log-probability concentration for higher shadows and
shows that independent sampling achieves the maximum entropy of
$m$-fold sparse integer sumsets and their positive parts
($\ell_1$-norm at most $k$) within $6mk\log(2k)$ bits, with an
$O_k(N\log^2(2N))$ deterministic estimator. Applying this bound
to $t$-copy bridged integer tensor networks gives a universal
growth criterion, an $O(1/\log t)$ variational rate at
polynomial heights, and uniform first-order asymptotics on
spanning-tree networks and binary cycles (including a sharp
constant-$4$ prime bound and Fourier-analytic construction);
all proofs are purely analytic, accompanied by an exact Python
verification suite.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A set of vertices in a projected hypergraph can span a clique
for two completely different reasons: it may be a genuine
hyperedge, or its pairs may have been assembled piece by piece
from other hyperedges. Can the rest of the graph tell these
explanations apart? Surprisingly, above a sharp threshold
governed not only by the maximum $2$-density but also by a
parity obstruction in the vertex degrees
(Theorem~\ref{thm:plant}), inserting a prescribed edge into a
sparse random graph union is indistinguishable in total
variation across the \emph{entire} graph from conditioning on
its presence. This yields a sharp converse to the heterogeneous
hypergraph recovery theorem of Morgan and Guo \cite{mg} in the
strict regimes, drives a critical branching-and-peeling
analysis at the boundary, and leads via a general
$O(mk\log(2k))$ sparse-sumset entropy comparison
(Theorem~\ref{thm:independent}) to sharp exponential multiplier
rates and first-order asymptotics for integer tensor networks.

Throughout, $\log$ is to base two, $\ln$ is natural and
$\Ent$ denotes Shannon entropy in bits. Write $K(T)=\binom T2$
for the pairs of a vertex set $T$. For each size $s$ in a
fixed set $\mathcal D\subseteq\{2,3,\ldots\}$, select each
$s$-subset of $[n]$ with probability
\[
 p_s=n^{1-s+\delta_s+o(1)},\qquad 0<\delta_s<1,
\]
independently over all sets and sizes. Write $X_s$ for the
selected sets of size $s$. We see only the simple graph
\[
           Y=\bigcup_{s\in\mathcal D}\ \bigcup_{T\in X_s} K(T).
\]
Our aim is to recover $X_d$ for $d=\max\mathcal D\ge3$.
Put $p=p_d$, $N=\binom nd$, $m=Np$, $D=\binom d2$ and
\begin{equation}\label{eq:intensity}
 \rho_s=\binom{n-2}{s-2}[-\ln(1-p_s)],\qquad
 \rho=\sum_s\rho_s=n^{-\tau+o(1)},\qquad
 \tau=1-\max_s\delta_s .
\end{equation}
Thus a fixed pair occurs with probability $1-\exp(-\rho)\sim\rho$.
For estimators based on $Y$ define the risk and list overlap by
\[
 \mathcal R=\inf_{\widehat X}\frac{\E|\widehat X\triangle X_d|}{m},
 \qquad
 \mathcal L(L)=\sup_{|\widehat X|\le L}
                      \frac{\E|\widehat X\cap X_d|}{m}.
\]

\begin{theorem}[Largest hyperedges]\label{thm:largest}
Assume that as $n\to\infty$ at least one of the following holds.
\begin{equation}\label{eq:regimes}
    p/\rho^D\to\infty,\qquad p/\rho^D\to0,\qquad
                        \rho_d/\rho\to0.
\end{equation}
Then, uniformly over nonnegative integer list sizes $L$,
\begin{equation}\label{eq:risk}
 \mathcal R=\min\{1,\rho^D/p\}+o(1),\qquad
 \mathcal L(L)=\min\left\{1,\frac{L}{N(p+\rho^D)}\right\}+o(1).
\end{equation}
Order the $d$-cliques of $Y$ arbitrarily and take the first
$L$, or all if fewer. This attains the second estimate.
\end{theorem}

In particular, for $\delta_*=\max_s\delta_s$, the boundary is
\begin{equation}\label{eq:mgbound}
               \delta_*=\frac{d-2}{d}+\frac{2\delta_d}{d(d-1)} .
\end{equation}
Below it the risk tends to zero, as in \cite[Theorem 1.1]{mg}.
Above it the risk tends to one, and every list of size $O(m)$
has vanishing overlap. This answers the first question of
\cite[Section 8]{mg} in the strict regimes. Indeed the two
inequalities are respectively $D\tau>d-1-\delta_d$ and
$D\tau<d-1-\delta_d$. At equality the last condition of
\eqref{eq:regimes} still gives a formula if the largest
hyperedges contribute a negligible fraction of the pair
intensity. The remaining boundary has a further transition.
If $p/\rho^D\to c\in(0,\infty)$ and $\rho_d/\rho\to b\in(0,1]$,
one can improve on the empty estimate by a nonvanishing amount
exactly when $c>(1-b)^D$ (Theorem~\ref{thm:criticalmix}).
When candidate cliques form small components, a random tree
gives the full limiting risk and list curve
(Theorem~\ref{thm:localrisk}). Example~\ref{ex:treeprob}
computes a limiting risk between $0.1962$ and $0.1968$ where
returning all cliques has limiting risk $0.25$.
For $b=1$, Theorem~\ref{thm:peeling} gives separate ranges
of constants with vanishing and nonvanishing error.

For a target below the largest size the problem changes.
A clique due to a larger hyperedge may be identifiable from
the extra vertices of that hyperedge. We obtain a separate
threshold for the second largest size in
Corollary~\ref{cor:second}. For more than one larger layer
we give sufficient conditions in both directions. Under strict
inequalities the errors have power bounds, even for lists
longer by a small power of $n$ on the impossible side
(Corollary~\ref{cor:powerloss}).

As an example of the largest layer result, take triangles and four-sets with
$p_3=n^{-29/20}$ and $p_4=c\,n^{-27/10}$, for fixed $c>0$.
Then $\rho\sim n^{-9/20}$ and $p_4/\rho^6\to c$.
The limiting risk is $\min(1,1/c)$ and a list of
$\lceil m\rceil$ four-sets recovers the fraction $c/(1+c)$.
The six pairs of a four-set cannot be partitioned into
triangles. Thus a proof that treats each planted triangle as
an indivisible unit would face an obstruction even in this
example.

\subsection{How to insert a single pair}
Theorem~\ref{thm:plant} addresses an insertion problem for
unions of random copies of any fixed simple graph $H$.
Suppose the expected number of selected copies through each
pair is $r=o(1)$. Insertion of a single specified edge is
asymptotically equivalent in total variation to conditioning
on its presence precisely when
\[
 r n^{1/\kappa}\to\infty,\qquad
 \kappa=\max\big\{1,m_2(H),2\mathbf1_{\{g(H)>1\}}\big\},
\]
for $H$ with at least two edges. Here $m_2(H)$ is the
maximum $2$-density and $g(H)$ the greatest common divisor
of the degrees. The comparison then holds for any fixed
set of inserted edges. The quantitative bound also allows
polynomially many insertions inside the strict power regimes.
It concerns the law of the whole graph, including the edges
away from the insertion.

For a clique $H$ the proof works as follows. First we retain
all pair multiplicities. Differentiating their
entropy in a Poisson model shows that planting a true
hyperedge is asymptotically equivalent to supplying each of
its pairs by a separate random hyperedge. This leaves a
divisibility obstruction. For example, every weighted degree
in a projection of triangles is even. To remove it, we
combine six clique identities along an alternating six-cycle.
We keep one pair fixed and randomize the four intermediate
vertices of the complementary path. After passing to the
simple graph, each path edge needs at most two random
hyperedges. A second moment bound makes the whole path
undetectable. This proves the assertion for one pair and
hence for a fixed graph.

\subsection{A partition estimate for bounded sets}
If we seek an average over all true edges, there is a simpler
approach. A degree vector can carry many bits even if
it is impossible to name a substantial fraction of the edges.
We estimate the logarithm of the posterior probability of a
typical true edge, with mean absolute error $O(k\log(2k))$
(Theorem~\ref{thm:posterior}). This works for any family of
sets of size at most $k$, sampled independently with unequal
probabilities or uniformly at fixed size. Reporting just the
union of the sets suffices for the same estimate.

For example, choose a uniform family of $m$ distinct $d$-sets
of $[n]$, where $d$ is fixed, and report all $r$-sets contained
in at least one chosen set, for $2\le r<d$. Put
\[
           \alpha=r-\frac{d-r}{\binom dr-1}.
\]
If $m=o(n^\alpha)$, returning every compatible $d$-set gives
expected symmetric difference $o(m)$. If $n^\alpha=o(m)$ and
$m=o(n^d)$, even with the multiplicities of the $r$-sets, no
list of size $O(m)$ contains more than $o(m)$ true sets in
expectation. This is Theorem~\ref{thm:shadow}.
Corollary~\ref{cor:masks} gives a corresponding formula for
any fixed family of coordinate projections.

\subsection{Counting sparse sums}
We can also ask for the number of possible observations.
Suppose a hypergraph is given and we select $m$ edges with
repetition. How many different vectors of labeled vertex degrees can
occur? Equivalently, how much information about the selection
can be conveyed by reporting just the degrees? With arbitrary
dependence among the choices one can make the degree vector
uniform on its range, by selecting one representation of each
vector. We show that for edges of bounded size one loses only
a bounded number of bits per edge by choosing the edges
independently from a single distribution.

Let
$A\subset\Z^d$ be a finite nonempty set with
$\|a\|_1\le k$ for all $a\in A$, where $k\ge1$ is an integer.
For $m\ge1$ write
\[
 mA=\{a_1+\cdots+a_m:a_i\in A\},\qquad
 (mA)_+=\{z_+:z\in mA\},
\]
where $(z_+)_i=\max(z_i,0)$. The second operation retains a
positive balance only after all additions have been made.

\begin{theorem}[Independent sampling]\label{thm:independent}
Let $X_1,\ldots,X_m$ take values in $A$, with arbitrary joint
law. Let $X'_1,\ldots,X'_m$ be independent with common law the
average of the $m$ marginal laws of the $X_i$. For either
$F(z)=z$ or $F(z)=z_+$,
\begin{equation}\label{eq:independent}
 \Ent\left(F\left(\sum_i X_i\right)\right)
 \le \Ent\left(F\left(\sum_i X'_i\right)\right)
                         +6mk\log(2k).
\end{equation}
The same bound holds if the independent variables have
different laws with that average. In particular
\begin{equation}\label{eq:sparse}
 0\le\log |F(mA)|-
    \max_{\mu}\Ent\left(F\left(\sum_{i=1}^m X'_i\right)\right)
       \le 6mk\log(2k),
\end{equation}
where the maximum is over common sampling laws $\mu$ on $A$.
For every $k$ and all sufficiently large $m$ there are sets
of zero-one vectors for which the gap is at least $c\,mk$,
with an absolute $c>0$.
\end{theorem}

The dimension can grow arbitrarily quickly with $m$. For
example, in the degree problem one takes $A$ to be the edge
incidence vectors. The estimate is asymptotically exact in
relative terms for the logarithm whenever the number of
bits per edge tends to infinity and $k$ is fixed.
Theorem~\ref{thm:greedy} gives a deterministic estimate with
additive error $O(mk\log(2k))$ from an explicit list of $N$
vectors. For fixed $k$ it uses $O_k(N\log^2(2N))$ operations
on words, assuming the nonzero positions have been relabeled
by integers in $[kN]$. No optimization over distributions is
required to run it.

The norm bound cannot be replaced by the number of nonzero
coordinates. Take $m=2$ and
\[
       A=\{(j,0),(0,j):1\le j\le L\}.
\]
There are at least $L^2$ sums. Two independent samples with
a common law fall on different axes with probability at most
$1/2$. On that event there are $L^2$ choices, and otherwise
there are at most $4L$. Conditioning on the event bounds the
entropy by $\tfrac32\log L+3$ for $L\ge4$. Thus the gap can
be unbounded even in dimension two for vectors supported
on one coordinate.

Our proof uses a local quantity attached to a single
row of a finite relation. We partition the columns of the row
and charge each block for the rarity of its projection under a
sampling law. Different rows can choose different partitions.
Example~\ref{ex:rectangles} shows why the score must take
account of individual rows. Proposition~\ref{prop:paired}
shows that its dependence on $k$ is sharp for a prescribed law.
The upper bound encodes a multiset of blocks. The lower bound estimates the information about one
draw contained in the full output. To handle signed sums we
bound the entropy of cancellations separately.

\subsection{An arithmetic application}
Consider an integer tensor network with $n$ vertices and with
only two nonzero output entries $A_0,A_1$, at the two constant
binary words. Join $t$ copies by bridges carrying two labels
and bound all local coefficients by $S$, a power of an integer
$b\ge2$. We count the positive integers $P$ for which
\[
                   \frac{|A_0|}{\gcd(|A_0|,|A_1|)}=P S^{nt}.
\]
Write $H_t(S)$ for the logarithm of the number of such
multipliers. The prime valuations of one-copy ratios are
signed vectors. Above a suitable cutoff they are sparse.
The positive part in Theorem~\ref{thm:independent} is exactly
the cancellation operation in a reduced numerator.

We prove a general criterion for exponential growth in terms
of the primes in one-copy numerators
(Theorem~\ref{thm:criterion}). A second result estimates
$H_t(S)/t$ with error $O(1/\log t)$ uniformly for $S\le t^B$
for every fixed $B$ (Theorem~\ref{thm:rate}). The estimate
allows any fixed base. The budget for \emph{each} of its prime
divisors enters the optimization.

At the transition the error in this second result can be as
large as the rate itself. We determine the leading term there
for a class including all trees and all binary cycles. For
example, on a binary cycle of any length $n\ge3$ in base two,
put $Y=S^3$. As $S,t\to\infty$ with no restriction on their
relative sizes,
\begin{equation}\label{eq:highlight}
 H_t(S)\sim \mathcal F\left(\frac{4Y}{\ln Y},
                              \frac{nt}{\log Y}\right),
 \qquad
 \mathcal F(u,v)=u\log(1+v/u)+v\log(1+u/v).
\end{equation}
The exponent three and the factor four come from a bound on
prime divisors and a matching construction for almost every
prime in the allowed interval. A separate construction on
trees leads to a difference of products of integers in
prescribed residue classes.

\subsection{Earlier work}
Young, Petri and Peixoto \cite{young} formulated Bayesian
reconstruction of higher-order interactions from network data.
Bresler, Guo and Polyanskiy \cite{bgp} studied recovery of a
random hypergraph from its graph projection. Bresler, Guo,
Polyanskiy and Yao \cite{bgpy} obtained thresholds for both
partial and exact recovery in the uniform model with independent
edges, with or without pair multiplicities. In their setting
$r=2$, our formula gives $\alpha=2d/(d+1)$, the same partial
recovery exponent. Gong, Li and Xu \cite{glx} treat independent
noise on the projected pairs. Morgan and Guo \cite{mg} study
several hyperedge sizes together. Their maximal clique estimator proves one direction of
\eqref{eq:mgbound}. The estimate in
Theorem~\ref{thm:posterior} averages over true sets. In
particular, by itself it gives no guarantee on a layer
consisting of a vanishing fraction of them. Our loss measures
expected overlap and symmetric difference, with no requirement
that every edge be reconstructed.

Unions of independently sampled small graphs occur in the
clustered random graph models of Bollob\'as, Janson and
Riordan \cite{bjr}. Chandrasekhar and Jackson \cite{cj}
study parameter estimation in networks generated by subgraphs.
Bresler, Guo and Polyanskiy \cite{bgpt} study decorrelation
when triangles are added to an independent-edge graph.
In Theorem~\ref{thm:plant} all edges arise from copies of
one fixed graph, and the edge density tends to zero. Entropy estimates for a clique projection already
enter the recovery argument of \cite{bgpy}. For insertion
we need the entropy of the multiplicities to additive
$o(1)$ per sampled copy. In \eqref{eq:entropyplant} we
obtain that precision from the probability of covering
one prescribed copy.

The union observation in Section~\ref{sec:recovery} is also
a noiseless nonadaptive group testing problem. Regard sets as
items and elements as tests. Listing all compatible candidates
is the COMP algorithm described in \cite{ajs}. We keep the
incidence pattern fixed and quantify what lists of a given
size can recover, even when the observation includes the
multiplicities. We use the entropy conventions and elementary
inequalities in \cite{ct}.

Ruzsa \cite{ruzsa} connected cardinality and entropy
inequalities for sumsets. Tao \cite{tao} developed direct and
inverse results for sums of independent random variables.
Madiman, Marcus and Tetali \cite{mmt} proved entropy and
cardinality inequalities for partition-determined functions.
We ask how well independent sampling approximates the
maximum output entropy for the \emph{same} finite generating
set and the \emph{same} number of summands. 

For a fixed finite generating set in an abelian semigroup the
size of its iterated sumset is eventually polynomial in the
number of summands, see Nathanson and Ruzsa \cite{sumsets}.
The bipartite degree problem has a polyhedral description.
For a connected bipartite graph the records are the lattice points in dilates of the bipartite
root polytope. Indeed, a real edge weighting with prescribed
integral degrees can be made integral by cancelling fractional
weights alternately along even cycles. A nonempty forest of
fractional edges would have a leaf of nonintegral degree.
For the Ehrhart theory of these polytopes see K\'alm\'an and
Postnikov \cite{rootpoly}. Our estimates allow the graph and
its vertex set to vary with $m$.

Placing a two-party identity tensor on each edge and applying
a local linear map at each vertex gives the graph tensor
description used in Section~\ref{sec:model}. Over fields, the asymptotic
conversion of shared diagonal tensors into a common diagonal
tensor has a min-cut formula due to Vrana and Christandl
\cite{vrana}. In the quantum max-flow problem of Cui, Freedman,
Sattath, Stong and Minton \cite{qmf}, the objective is the
rank of a linear map represented by a network. In our application the locations
of the two surviving entries are fixed in advance. The restrictions
on coefficients and the arithmetic of their ratio are essential.

Arithmetic tensor geometry \cite{atg} provides another motivation
for keeping track of integer local maps. Related questions
include the cost of a realization on a line \cite{line} and
local criteria for integral restrictions of diagonal tensors
\cite{diagonal}. The present problem arose from the study of
priced realizations in \cite{forests}. We fix the edge sizes
throughout. A separate local map acts at every vertex of every copy. Our results concern exact equality over $\Z$.

\section{Conditioning and insertion in a random graph union}\label{sec:plant}

For random objects $A,B$ on the same state space write
$A\simeq B$ if their laws have total variation distance $o(1)$.
We use the same notation for laws. Applying a common random
map cannot increase total variation. In particular, we may
add the same independent noise to both sides of a comparison.

Let $H$ be a fixed simple graph with $q\ge2$ edges and
no isolated vertices. On $[n]$ choose independent Poisson
counts of every copy of $H$, with the same mean. Write $W$
for the vector of edge multiplicities, $G=\supp W$ for their
simple union and $r$ for the mean count at a given pair.
We assume $0<r=o(1)$. With $M=\binom n2$ the expected number
of selected copies, with repetitions, is $Mr/q$. Equivalently
we may select a Poisson number of independent uniform embeddings
of $H$. We identify graphs with edge sets. Write $v(J)$ and
$e(J)$ for the numbers of vertices and edges of $J$, and put
\[
 m_2(H)=\max_{\substack{J\subseteq H\\ e(J)\ge2}}
             \frac{e(J)-1}{v(J)-2},\qquad
 g(H)=\gcd\{\deg_H(x):x\in V(H)\}.
\]

For a quantitative statement put
\[
 \Delta=\frac{n^{-1/m_2(H)}}r,\qquad
 \xi=1+\mathbf1_{\{g(H)>1\}},\qquad
 \eta=r+\Delta\log(2/\Delta)\quad(\Delta\le1).
\]
Write $d_{\rm TV}$ for total variation distance.

\begin{theorem}[Insertion threshold]\label{thm:plant}
For a single specified pair $f$ the following are equivalent.
\begin{align}
  &G\cup\{f\}\simeq(G\mid f\in G),\label{eq:invariant}\\
  &n^{1/m_2(H)}r\to\infty,\quad nr\to\infty,\quad
     nr^2\to\infty\ \text{if }g(H)>1.\label{eq:density}
\end{align}
Under \eqref{eq:density}, for any fixed simple graph $F$,
uniformly over its embeddings,
\begin{equation}\label{eq:plant}
 \Prob(F\subseteq G)\sim r^{e(F)},\qquad
                G\cup F\simeq (G\mid F\subseteq G).
\end{equation}
More precisely, under \eqref{eq:density}, for every
$F$ with $k=e(F)$, possibly growing with $n$,
\begin{equation}\label{eq:uniforminsert}
 d_{\rm TV}\big(G\cup F,(G\mid F\subseteq G)\big)
       \ll_H k\left(\eta^{1/4}+(nr^\xi)^{-1/2}\right).
\end{equation}
\end{theorem}

The left side for $F=\{f\}$ is half the mean absolute
deviation from one of
$\Prob(f\in G\mid G\setminus\{f\})/\Prob(f\in G)$, by
comparing the two densities on the other pairs. If
$r=n^{-\theta+o(1)}$ with $0<\theta<1/\kappa$ as in
the introduction, \eqref{eq:uniforminsert} permits
$n^\epsilon$ prescribed edges for some $\epsilon>0$.

For $H=K_\ell$, $\ell\ge3$, the conditions reduce to
\begin{equation}\label{eq:cliquecondition}
        n^{2/(\ell+1)}r\to\infty
         \quad\Longleftrightarrow\quad
          n^{\ell-2}r^{\binom\ell2-1}\to\infty .
\end{equation}
For a single edge as $H$, independence gives equality of
the two laws in \eqref{eq:plant} at every $n$.
The degree condition matters already for a four-cycle.
Attaching one pendant edge keeps $m_2=3/2$ but changes $g$
from two to one. At $r=n^{-3/5}$ insertion is equivalent
to conditioning for the graph with the pendant edge and
fails for the four-cycle. For a matching of at least two
edges, $m_2=1/2$ and the condition $nr\to\infty$ is essential.

\subsection{Witnesses for a prescribed set of pairs}
Let $B_f$ be the incidence vector of a uniform copy of $H$
containing the pair $f$, and $J_f=B_f-\mathbf1_{\{f\}}$.
Each use of either symbol in a random sum takes a fresh
independent sample, also independent of $W$.

\begin{lemma}\label{lem:separate}
For $k=e(F)$ and $k^2\Delta\le1$ we have
\begin{align}
 \Prob(F\subseteq G)&=r^k(1+O_H(kr+k^2\Delta)),\label{eq:many}\\
 d_{\rm TV}\left((W\mid F\subseteq G),W+\sum_{f\in F}B_f\right)
       &\ll_H kr+k^2\Delta .\label{eq:suppliers}
\end{align}
\end{lemma}
\begin{proof}
Call each sampled copy a point, distinguishing repetitions.
Let $Z_F$ count assignments of the pairs in $F$ to distinct
points supplying them. For any bounded function $\psi$,
\[
      \E[Z_F\psi(W)]=r^k\,\E\psi\left(W+\sum_{f\in F}B_f\right).
\]
To see this, specify the location of every assigned point.
At a location of mean $\lambda$ used $j$ times the falling
factorial of its count multiplies the Poisson mass at $i$
into $\lambda^j$ times the mass at $i-j$. Summing over the
locations gives a factor $r$ and a uniform supplier for each
prescribed pair.

For $A$ a nonempty set of pairs let $\lambda_A$ be the mean
number of points supplying all of $A$. It equals $r$ for a
singleton. If $b=e(A)\ge2$ and $A$ uses $j$ vertices,
\[
     \lambda_A\ll_H rn^{2-j}\le r^b\Delta^{b-1}
\]
whenever $A$ embeds into $H$, by the definition of $m_2(H)$.
Otherwise $\lambda_A=0$. Grouping the assignments in the
ordinary product of counts by their common suppliers gives
\begin{equation}\label{eq:factorial}
 \frac{\E\prod_{f\in F}W_f}{r^k}
   =\sum_{\pi\vdash F}\prod_{A\in\pi}\frac{\lambda_A}{r^{e(A)}}
   \le \exp\left(C_H\sum_{b=2}^{q} k^b\Delta^{b-1}\right).
\end{equation}
For the inequality sum over arbitrary collections of
nonsingleton blocks, dropping disjointness, and use
$1+x\le\exp x$. The last bound is $1+O_H(k^2\Delta)$.
On the other hand
$\Prob(F\subseteq G)\ge(1-e^{-r})^k\ge r^k(1-kr)$
by positive association of increasing events for independent
counts. This association follows by conditioning one coordinate
at a time and using nonnegative covariance in one dimension.
This proves \eqref{eq:many}. Both $Z_F$ and the indicator of
coverage are bounded by $\prod_{f\in F}W_f$. Their expected
absolute difference is thus at most
$2\E\prod W_f-r^k-\Prob(F\subseteq G)$. Normalizing the two
weights and applying the first identity proves
\eqref{eq:suppliers}.
\end{proof}

We will also use a direct form of this argument for fixed
$F$. Classify the points by their intersection with $V(F)$
and their edges on that intersection. Distinct classes have
independent Poisson counts. A class on $j\ge2$ vertices
has mean $O_{F,H}(r n^{2-j})$. For each required pair, the
class supplying it and meeting no other vertex of $F$ has
mean $(1+O_{F,H}(1/n))r$. If $\Delta\to0$, assigning any
required pair to a class on at least three vertices costs
$o(r^k)$ in total coverage probability. Indeed, for such a
class supplying $b\ge1$ required pairs, $rn^{2-j}=o(r^b)$
and there are finitely many assignments. Thus, conditional
on coverage, with probability $1-o(1)$ each required
two-vertex class is nonempty. Conditioning independent rare
Poisson counts to be positive is within $o(1)$ in total
variation of adding one point to each. This recovers
\eqref{eq:suppliers} qualitatively.

\subsection{An entropy derivative}
\begin{lemma}\label{lem:entropyplant}
If $\Delta\to0$, for each fixed copy $T$ of $H$,
\begin{equation}\label{eq:identity}
                        d_{\rm TV}\left(W,W+\sum_{f\in T}J_f\right)\ll_H\eta^{1/4}.
\end{equation}
\end{lemma}
\begin{proof}
Write $M=\binom n2$ and parameterize the process by its
expected total number $t=Mr/q$ of points. Use $P_t$ for
the law of $W_t$ and $h(t)=\Ent(W_t)$. Put
$v=\mathbf1_{T}$. For $t>0$,
\begin{equation}\label{eq:deriv}
 h'(t)=\KL(\operatorname{Law}(W_t+v)\Vert P_t).
\end{equation}
Indeed, differentiating $P_t$ gives the average over all
copies of $H$ of the translated laws minus $P_t$. Each
translation preserves entropy, so differentiating entropy
gives the average of the displayed divergences, all equal by
symmetry. For justification, a possible vector $w$ determines
the total $j=\|w\|_1/q$ of points, and
$P_t(w)=e^{-t}t^j a_w$ with
$A_n^{-j}/j!\le a_w\le1/j!$, where $A_n$ is the number of
copies of $H$ on $[n]$. On compact subintervals
of $t>0$ the differentiated series therefore converges
absolutely and locally uniformly, by the Poisson tails.
The derivative is nonincreasing by adding independent
increments and applying data processing.

We need the constant term in the following entropy estimate.
\begin{equation}\label{eq:entropyplant}
             h(t)=qt\big(\log(1/r)+\log\ee+O_H(\eta)\big).
\end{equation}
For the upper bound each count has entropy at most
$(1+r)\log(1+r)-r\log r$, by comparison with the geometric
law. For the lower bound use \eqref{eq:deriv} at $ut$,
$0<u\le1$. Its first law is supported on coverage of $T$.
In the finite partition sum in \eqref{eq:factorial} replace
$r$ by $ur$ and $\Delta$ by $\Delta/u$. A partition with
$j$ blocks contributes at most $O_H((\Delta/u)^{q-j})$,
and the singleton term is one. Hence
\[
   \Prob(T\subseteq G_{ut})\le(ur)^q(1+C_H\Delta/u)^q,\qquad
   h'(ut)\ge q\log\frac1{ur}-q\log(1+C_H\Delta/u).
\]
Splitting the integral at $u=\Delta$ bounds the integral
of the last logarithm on $(0,1)$ by
$O_H(\Delta\log(2/\Delta))$. Integration from zero gives
\eqref{eq:entropyplant}, since $h(0)=0$ by the same geometric
upper bound.

For $0<a<1/2$ the derivative at $t$ is at most
$(h(t)-h((1-a)t))/(at)$. By \eqref{eq:entropyplant} this
is at most $q\log(1/r)+O_H(a+\eta/a)$, as the error parameter
at $(1-a)t$ is $O(\eta)$. Assuming $\eta<1/4$ (as otherwise
\eqref{eq:identity} is trivial), take $a=\sqrt\eta$. The divergence in \eqref{eq:deriv} equals the
negative logarithm of the covering probability plus the
divergence from the conditional law given coverage. The
latter divergence is $O_H(\sqrt\eta)$ by the lower bound on
the negative logarithm above. By Pinsker's inequality
and \eqref{eq:suppliers},
\[
            W+v\simeq (W\mid T\subseteq G)
                         \simeq W+\sum_{f\in T}B_f .
\]
Subtracting the same deterministic vector $v$ on the two
sides gives \eqref{eq:identity}, since the two distances
are $O_H(\eta^{1/4})$ and $O_H(r+\Delta)$, respectively. This subtraction is the
reason to keep the multiplicities at this stage.
\end{proof}

\subsection{Hiding a bounded number of additional copies}
\begin{lemma}\label{lem:path}
The following two comparisons average over the indicated
random choices.
\begin{enumerate}
\item If $nr\to\infty$ and $f$ is a uniform pair, then
$W+\sum_{j=1}^b B_f\simeq W$ for $b=1,2$.
\item If $nr^2\to\infty$, fix distinct $a,b$ and choose an
ordered list of four distinct vertices uniformly outside
$\{a,b\}$. Write $f_1,\ldots,f_5$ for the successive pairs
of the path from $a$ through this list to $b$. For either
multiplicity vector $(m_i)=(1,2,1,2,1)$ or $(2,1,2,1,2)$,
\begin{equation}\label{eq:path}
                W+\sum_{i=1}^5\sum_{j=1}^{m_i}B_{f_i}\simeq W .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Split the Poisson process into $b_0$ independent processes
of equal intensity, one per added point. We prove the stronger
comparison on these colored point configurations. Let
$r_0=r/b_0$. In one color, adding a uniform point through a
specified pair $f$ has likelihood ratio $W_f^{(0)}/r_0$,
where $W_f^{(0)}$ counts points through $f$ in that color.
This follows by taking the ratio of consecutive Poisson masses
and averaging over the possible point locations.

Conditionally on the specified pairs, the likelihood ratio
is the product of these factors. Expand the second moment of
its average using two independent choices of the pair or path.
For one color with specified pairs $f,g$ in these choices,
the covariance is the mean number of points supplying both, so
\[
  \frac{\E W_f^{(0)}W_g^{(0)}}{r_0^2}
       =1+\frac{\Prob(g\in\supp B_f)}{r_0}.
\]
For $f\ne g$ this is $1+O_H(1/(nr))$. For $f=g$ it is
$1+1/r_0$. In the first assertion the two uniform pairs
agree with probability $1/M$. Thus the second moment is
at most $1+o(1)+O(1/(n^2r^2))=1+o(1)$.

In the second assertion, if the two lists have $j$ common
internal vertices, at most $2j$ colors can have matching pairs.
Indeed, if $j<4$, the subgraph of the first path on the
common vertices and the endpoints has at most $j$ edges,
since it cannot connect the endpoints. Each counts at most
twice. If $j=4$ there are at most eight colors. The probability
of $j$ common vertices is $O(n^{-j})$. The second moment
is therefore at most
\[
             1+o(1)+O\left(\sum_{j=1}^4(nr^2)^{-j}\right)
                   =1+o(1).
\]
In both cases the mean is one. By Cauchy--Schwarz the
total variation distances are $O_H((nr)^{-1/2})$ in the
first case and $O_H((nr^2)^{-1/2})$ in the second. Indeed
in the second case the contribution above one from paths
with no matching colors is $O_H(1/(nr))$. Forgetting the
colors proves the assertions with the same bounds.
\end{proof}

\begin{figure}[tb]
\centering
\setlength{\unitlength}{1pt}
\begin{minipage}[c]{.43\linewidth}
\centering
\begin{picture}(170,107)(0,-8)
\linethickness{0.6pt}
\put(53,78){\line(1,0){64}}
\put(25,43){\line(4,5){28}}
\put(25,43){\line(4,-5){28}}
\put(53,8){\line(1,0){64}}
\put(117,8){\line(4,5){28}}
\put(117,78){\line(4,-5){28}}
\put(53,78){\circle*{4}}\put(117,78){\circle*{4}}
\put(25,43){\circle*{4}}\put(145,43){\circle*{4}}
\put(53,8){\circle*{4}}\put(117,8){\circle*{4}}
\put(49,87){\makebox(0,0){$a$}}\put(121,87){\makebox(0,0){$b$}}
\put(13,43){\makebox(0,0){$v_1$}}\put(157,43){\makebox(0,0){$v_4$}}
\put(49,-1){\makebox(0,0){$v_2$}}\put(121,-1){\makebox(0,0){$v_3$}}
\put(85,89){\makebox(0,0){$+e$}}
\put(54,56){\makebox(0,0){$-f_1$}}\put(116,56){\makebox(0,0){$-f_5$}}
\put(54,30){\makebox(0,0){$+f_2$}}\put(116,30){\makebox(0,0){$+f_4$}}
\put(85,19){\makebox(0,0){$-f_3$}}
\end{picture}
\end{minipage}%
\begin{minipage}[c]{.55\linewidth}
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
Path pair & $f_1$ & $f_2$ & $f_3$ & $f_4$ & $f_5$\\
\midrule
Common additions & 1 & 1 & 1 & 1 & 1\\
Total on the $+$ side & 1 & 2 & 1 & 2 & 1\\
Total on the $-$ side & 2 & 1 & 2 & 1 & 2\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{The pair $e$ is fixed. Randomizing $v_1,\ldots,v_4$
hides both sets of additions in the table. Only $J_e$ remains
on the positive side.}\label{fig:six}
\end{figure}

\subsection{Integer relations and the passage to a simple graph}
\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:plant}]
For a multiset $U$ of pairs let $J(U)$ be the sum of
independently sampled $J_f$ over its occurrences.
By \eqref{eq:identity} and repeated convolution,
$W+J(U)\simeq W$ when $U$ is a multiset sum of boundedly
many copies of $H$. Consequently, if
$U_+-U_-=V_+-V_-$ as integer vectors and $V_+,V_-$ are such
multiset sums, then
\begin{equation}\label{eq:trade}
 W+J(U_+)\simeq W+J(U_++V_-)
   \ \stackrel{\rm law}{=}\ W+J(U_-+V_+)\simeq W+J(U_-).
\end{equation}
This uses no cancellation of a random summand.

Write $x\equiv y$ if the difference of the integer vectors
is a signed sum of $O_H(1)$ copies of $H$. Identify a pair
with its unit vector. On an alternating four- or six-cycle
the sum of the positive pairs is equivalent to the sum of
the negative pairs. To see this, choose an edge of $H$ and
map it to each successive pair, with its first endpoint
always in the same bipartition class. Embed the remaining
vertices in the same positions outside the cycle each time.
All other edges cancel in the signed sum since each cycle
vertex occurs once with each sign and in the same role.

Fix $e=\{a,b\}$. We claim that
\begin{equation}\label{eq:onepair}
                       G\cup\supp J_e\simeq G .
\end{equation}
First suppose $g(H)=1$. For distinct $u,v$, the difference
$uz-vz$ is independent of $z\notin\{u,v\}$ modulo $\equiv$,
by a four-cycle. Place a vertex of $H$ of degree $h$ at $u$
and then at $v$, keeping all other vertices fixed outside
$\{u,v\}$. Taking the difference yields $h(uz-vz)\equiv0$.
B\'ezout's identity now gives $uz\equiv vz$, and hence
$e\equiv f$ for every pair $f$. All combinations have bounded
length since $H$ is fixed. By \eqref{eq:trade},
$W+J_e\simeq W+J_f$. Add an independent $B_f$ to both,
take supports, and average over a uniform $f$. On the right
we can replace $J_f$ by a fresh $B_f$ because $f$ is covered.
The first assertion of Lemma~\ref{lem:path}, used with one
and two additions respectively, gives \eqref{eq:onepair}.

Now suppose $g(H)>1$. First fix the path in
Lemma~\ref{lem:path}. Put $U_+=\{e,f_2,f_4\}$ and
$U_-=\{f_1,f_3,f_5\}$. The alternating six-cycle in
Figure~\ref{fig:six} gives $U_+\equiv U_-$. Add independent $B_{f_i}$, one for each
of the five path edges, to both ends of \eqref{eq:trade}
and take supports. On each path edge a further $J_{f_i}$
may be replaced by a fresh $B_{f_i}$. The left side has
the first multiplicity vector of Lemma~\ref{lem:path}
and an independent $J_e$. The right side has the second
vector. All comparisons for fixed paths are uniform by
symmetry. Averaging and applying \eqref{eq:path} gives
\eqref{eq:onepair} in this case too.

Each comparison in \eqref{eq:trade} uses a bounded number
of instances of \eqref{eq:identity}. Thus the distance in
\eqref{eq:onepair} is $O_H(\eta^{1/4}+(nr^\xi)^{-1/2})$.
Now add $F$ and use \eqref{eq:onepair} successively for
its $k$ pairs. The resulting graph has the law of the
support on the right of \eqref{eq:suppliers}. For
$k^2\Delta\le1$ the additional error in that comparison is
$O_H(kr+k^2\Delta)=O_H(k\eta^{1/4})$. For $k^2\Delta>1$
the bound in \eqref{eq:uniforminsert} is trivial.
This proves both \eqref{eq:uniforminsert} and \eqref{eq:plant}.
\end{proof}

\subsection{Three obstructions}
No density assumption beyond $0<r=o(1)$ is needed for
conditioning on a single pair. The count through $f$ is
Poisson of mean $r$.
In particular
\begin{equation}\label{eq:givenedge}
            (G\mid f\in G)\simeq G\cup\supp B_f .
\end{equation}

\begin{proof}[Proof of necessity in Theorem~\ref{thm:plant}]
Suppose first that $n^\gamma r$ stays bounded on a subsequence,
where $\gamma=1/m_2(H)$. Fix $J\subseteq H$ attaining $m_2(H)$
and a distinguished edge of $J$. In $G\cup\{f\}$ look for
a copy of $J$ mapping that edge to $f$. For a prescribed
embedding the probability that the other $e(J)-1$ pairs are
present is $O(n^{-\gamma(e(J)-1)})=O(n^{2-v(J)})$.
Indeed, in the class argument of Lemma~\ref{lem:separate}
a class meeting $j$ vertices and supplying $b$ pairs costs at
most $O(n^{2-j-\gamma})=O(n^{-\gamma b})$.
There are $O(n^{v(J)-2})$ embeddings, so the sum of their
probabilities is bounded and the maximum tends to zero.
The events of failure are decreasing in independent counts
and hence positively associated, as in Lemma~\ref{lem:separate}.
The product of the failure probabilities stays bounded away
from zero. Hence with probability bounded away from zero no
such copy occurs. Independently, $B_f$ supplies one with
probability at least $1/q$, by assigning the distinguished
edge of $H$ to $f$. The event is increasing, so
\eqref{eq:givenedge} separates the laws in \eqref{eq:invariant}.

For the other two obstructions we give the collision estimate
used below. Consider a Poisson number of independent random
subsets of $M'$ sites, with mean number of subsets $t'$.
A subset has bounded size, mean size $\mu$ bounded away
from zero, and covers each site with probability $\mu/M'$.
Assume two independent subsets have at least two common sites
with probability $o(1/M')$. Let $r=t'\mu/M'$ and assume
$M'\to\infty$, $M'r^2/2\to\lambda<\infty$. Then
\begin{equation}\label{eq:collisions}
       \sum_i |S_i|-\left|\bigcup_i S_i\right|
                \ \xrightarrow{\ \mathrm{law}\ }\ 
                               \operatorname{Poisson}(\lambda).
\end{equation}
In fact, count unordered intersecting pairs of subsets. In
its $h$th factorial moment, ordered lists of $h$ disjoint
index pairs contribute
\[
 \frac{(t')^{2h}}{2^h}
       \left(\frac{\mu^2}{M'}+o(1/M')\right)^h
                           \longrightarrow\lambda^h .
\]
For a pattern of pairs on $j$ indices with $b$ connected
components, expose a spanning forest. Each new subset has
probability $O(1/M')$ of meeting its parent. The contribution
is $O((t')^j (M')^{b-j})=O((M')^{b-j/2})$, which vanishes
unless every component is a single pair. This proves the
Poisson limit by factorial moments. With probability tending
to one no two subsets meet twice and no index occurs in
two intersecting pairs, by the same bounds. On this event
the count equals the left side of \eqref{eq:collisions}.

If $nr$ is bounded on a subsequence, use the $M'=\binom n2$
pairs as sites and the copies of $H$ as subsets. Two copies
sharing at least two edges share at least three vertices,
an event of probability $O_H(n^{-3})=o(1/M')$. Pass to a
further subsequence with $M'r^2/2\to\lambda<\infty$. Since
the sum of the sizes is divisible by $q$, for a primitive
$q$th root of unity $\omega$ we have
\[
       \E\omega^{e(G)}\longrightarrow
                    \exp\big(\lambda(\omega^{-1}-1)\big)\ne0.
\]
Adding $B_f$ changes the count by $q$ with probability
$1-o(1)$, since its pairs meet $G$ with probability at most
$qr$. Adding $f$ alone changes it by one with probability
$1-o(1)$. Thus the limits of the bounded test differ.

Finally, if $g(H)>1$ and $nr^2$ is bounded, take the $n-1$
pairs at one endpoint of $f$ as sites. Use only copies
containing that endpoint. Their number is Poisson by thinning,
and their incident edge sets, given their sizes, are uniform.
Two such sets meet twice with probability $O_H(n^{-2})$.
Each site still has mean count $r$. Repeat the argument
with the degree at this endpoint and a primitive $g(H)$th
root of unity. Adding $B_f$ changes the degree by a multiple
of $g(H)$ with probability $1-o(1)$, whereas adding $f$
changes it by one. In both cases \eqref{eq:givenedge}
contradicts \eqref{eq:invariant}.
\end{proof}

\section{The largest layer in a mixture}\label{sec:largest}

\begin{proof}[Proof of Theorem~\ref{thm:largest}]
We use independent Poisson counts of mean $-\ln(1-p_s)$ at
each $s$-set. Retaining the occupied sets gives precisely the
stated Bernoulli model. For a fixed $d$-set $T$ put
$E_T=\{T\in X_d\}$ and $C_T=\{K(T)\subseteq Y\}$.
Write $c_n=\Prob(C_T)$, independent of $T$. We will prove
\begin{equation}\label{eq:tvtrue}
       c_n\sim p+\rho^D,\qquad (Y\mid E_T)\simeq(Y\mid C_T).
\end{equation}

\smallskip
\noindent\emph{False cliques.}
Condition on $E_T^c$. As in Lemma~\ref{lem:separate},
group sources by their intersection with $T$. A specified
intersection of size $j\ge2$ has total intensity
$O(\rho n^{2-j})$. Only $j\le d-1$ can occur, because $d$
is the largest size and $T$ has been excluded. If $\tau\ge2/d$,
each such class has probability of being occupied at most
$n^{-(2/d)\binom j2+o(1)}$, since
$j-2+2/d\ge(2/d)\binom j2$. Summing over the finitely
many ways to cover $K(T)$ gives
\[
   \Prob(C_T\mid E_T^c)\le n^{-(d-1)+o(1)}=o(p).
\]
Also $\rho^D=o(p)$ in this case. Hence \eqref{eq:tvtrue}
holds as $E_T\subseteq C_T$.

Suppose $\tau<2/d$. For $3\le j\le d-1$ we have
$\rho n^{2-j}=o(\rho^{\binom j2})$. Each two-vertex class has
mean $(1+O(1/n))\rho$. The proof of Lemma~\ref{lem:separate}
now gives
\[
                       \Prob(C_T\mid E_T^c)\sim\rho^D .
\]
This proves the first assertion in \eqref{eq:tvtrue} and
both assertions if $\rho^D=o(p)$.

\smallskip
\noindent\emph{Law of the rest of the graph.}
It remains to consider $p=o(\rho^D)$ or $\rho_d=o(\rho)$
when $\tau<2/d$. Given $C_T$ and $E_T^c$, up to $o(1)$ in
total variation we see an unconditional graph $Y$ with an
independent random clique added for each $f\in K(T)$. Its
size is $s$ with probability $\rho_s/\rho$, and its vertices
are uniform given $f$ and $s$. Indeed, use a point in each
two-vertex class as in \eqref{eq:suppliers}. Allowing it to
hit further vertices of $T$ costs $O(1/n)$, and restoring an
independent Poisson count at $T$ costs at most $p=o(1)$.

Pass to a subsequence on which every $\rho_s/\rho$ has a
limit. Sizes with limit zero can be discarded with probability
$o(1)$. Each remaining size $3\le s<d$ satisfies
$n^{2/(s+1)}\rho_s\to\infty$, since $\tau<2/d$. If $d$
itself remains, we must have $p=o(\rho^D)$, and
\[
       n^{d-2}\rho_d^{D-1}\asymp \rho^D/p\longrightarrow\infty
\]
by \eqref{eq:intensity}. Thus \eqref{eq:onepair} is
available in the corresponding independent layer for each
such size, and for size two no extra pair is added. Apply
it successively, taking unions with the other independent
layers and additions. The resulting law is within $o(1)$ of
that of $Y\cup K(T)$, exactly the law given $E_T$.
This proves \eqref{eq:tvtrue} by mixing the two conditional
laws and using the subsequence principle.

\smallskip
\noindent\emph{Optimal loss.}
Let $\mathcal C$ be the family of all $d$-cliques in $Y$.
By symmetry the error in \eqref{eq:tvtrue} is uniform in $T$.
For any estimator it follows by summing over $T$ that
\begin{equation}\label{eq:overlap}
       \frac{\E|\widehat X\cap X_d|}{m}
         =\frac{\E|\widehat X\cap\mathcal C|}{Nc_n}+o(1),
\end{equation}
uniformly in the estimator. We also have
$|\mathcal C|/(Nc_n)\to1$ in $L^1$. Indeed, averaging
the conditional laws in \eqref{eq:tvtrue} over $T$ gives
densities $\E(|X_d|\mid Y)/m$ and $|\mathcal C|/(Nc_n)$
with respect to the law of $Y$. Their $L^1$ distance
tends to zero, and the first density tends to one in $L^1$
by the binomial variance bound and $m\to\infty$.
Taking $\min(L,|\mathcal C|)$ compatible candidates in
\eqref{eq:overlap} proves the list formula.

For symmetric difference we may restrict to
$\widehat X\subseteq\mathcal C$. The normalized risk of this
estimator is
\[
            1+(c_n/p-2)\frac{\E|\widehat X|}{Nc_n}+o(1).
\]
Minimizing the affine part amounts to taking either the
empty family or all of $\mathcal C$. This gives
$\min(1,c_n/p-1)+o(1)$, as required.
\end{proof}

\begin{corollary}[Other layers]\label{cor:noise}
Fix any $d\in\mathcal D$, now allowing larger sizes in the
model. Suppose some $\ell\in\mathcal D$ satisfies
$\rho_\ell=o(1)$ and either $\ell=2$ or
$n^{2/(\ell+1)}\rho_\ell\to\infty$. If
$p_d=o(\rho_\ell^{\binom d2})$, the optimal normalized
symmetric difference for $X_d$ tends to one, and every list
of size $O(\E|X_d|)$ has vanishing overlap.
\end{corollary}
\begin{proof}
Let $G$ be the projection of layer $\ell$ alone. For any
$d$-set $T$, the law given $T\in X_d$ can be produced by
adding $K(T)$ to the full observation, even when $d=\ell$.
By Theorem~\ref{thm:plant} we may instead condition on
$K(T)\subseteq G$ with an $o(1)$ error in total variation.
Thus for any estimator
\[
 \Prob(T\in\widehat X\mid T\in X_d)
 \le o(1)+\frac{\Prob(T\in\widehat X)}
                  {(1+o(1))\rho_\ell^{\binom d2}} .
\]
Sum over $T$ to obtain vanishing overlap whenever
$\E|\widehat X|=O(\E|X_d|)$. This includes an optimal
estimator for symmetric difference, by comparison with the
empty family.
\end{proof}

\begin{corollary}[Second largest size]\label{cor:second}
Let $d\ge3$ be the second largest size and $j>d$ the largest.
Write $D=\binom d2$ and $\tau_0=1-\max_{s\le d}\delta_s$,
with the maximum over sizes present. Off the two equality
surfaces the optimal normalized symmetric difference for
$X_d$ tends to zero if
\begin{equation}\label{eq:second}
       D\tau_0>d-1-\delta_d,\qquad 1-\delta_j>2/(j+1).
\end{equation}
If either inequality is strictly reversed the risk tends
to one and every list of size $O(\E|X_d|)$ has vanishing
overlap.
\end{corollary}
\begin{proof}
For the first converse, the observation without the $j$-sets
is at least as informative, since their independent projection
can be added afterwards. Apply Theorem~\ref{thm:largest}.
For the second let $r_*=\max(\rho_j,\rho_d)$. Strict reversal
gives $n^{2/(d+1)}r_*\to\infty$ and
$p_d=O(r_* n^{2-d})=o(r_*^D)$. Apply
Corollary~\ref{cor:noise} on each subsequence with the same
maximizing size.

Suppose \eqref{eq:second} holds. The first inequality implies
$\tau_0>2/(d+1)$ since $1-\delta_d\ge\tau_0$. Hence
$\rho=o(n^{-2/(j+1)})$. Delete every pair in any $j$-clique
and return the surviving $d$-cliques. All pairs supplied by
the largest layer have been deleted. The expected number of
false positives is therefore $o(\E|X_d|)$ by the false clique
count in the proof of Theorem~\ref{thm:largest} on the lower
layers.

Condition on a given true $d$-set $T$. For a $j$-set meeting
$T$ in $h\ge2$ vertices we still need $\binom j2-\binom h2$
pairs. A supplier class meeting this $j$-set in $i\ge2$
vertices has mean $O(\rho n^{2-i})=o(n^{-2\binom i2/(j+1)})$
for $i\le j$, omitting the planted set. The covering argument
and a union bound give probability at most
\[
    \sum_{h=2}^d o\big(n^{j-h-2(\binom j2-\binom h2)/(j+1)}\big)
            =\sum_{h=2}^d o\big(n^{(j-h)(2-h)/(j+1)}\big)=o(1)
\]
that any pair of $T$ is deleted. This proves achievability.
\end{proof}

The same deletion argument applies when $j$ is the smallest
size above $d$ and $\rho=o(n^{-2/(j+1)})$, since every larger
clique is a union of $j$-cliques. It need not settle the case
of several larger layers at different intensities.

For sizes $2$ and $j$ alone there is also a direct rule
for the pair layer. If $\delta_2>\delta_j$ return the whole
graph. If $\delta_2<\delta_j$ and $1-\delta_j>2/(j+1)$,
use the same deletion rule, which leaves no false pairs.
Both procedures have vanishing normalized error in the
indicated ranges. For $\delta_2<\delta_j$ and
$1-\delta_j<2/(j+1)$, Corollary~\ref{cor:noise} gives
risk tending to one.

\begin{corollary}[Strict regimes]\label{cor:powerloss}
For either of the two largest sizes $d\ge3$, off the equality
surfaces in the corresponding criterion, there is a constant
$\epsilon>0$ such that on the achievable side
$\mathcal R=O(n^{-\epsilon})$. On the other side,
\[
    1-\mathcal R=O(n^{-\epsilon}),\qquad
    \mathcal L(\lfloor m n^\epsilon\rfloor)=O(n^{-\epsilon}).
\]
Here the risk, overlap and $m$ refer to the target layer.
\end{corollary}
\begin{proof}
On the achievable side the finitely many coverage bounds for
false cliques and for deletions have strict exponent slack.
For a largest target in the opposite regime take $\ell$ with
$\rho_\ell=n^{-\tau+o(1)}$. Then $p_d/\rho_\ell^D$
decays as a power. If $\ell<d$, we have $\tau<2/d\le
2/(\ell+1)$. If $\ell=d$, strict reversal implies
$(D-1)\tau<d-2$, again giving $\tau<2/(\ell+1)$.
For $\ell\ge3$ the error in \eqref{eq:uniforminsert} thus
decays as a power. For $\ell=2$ it is zero. The proof
of Corollary~\ref{cor:noise} bounds overlap by this error
plus $O(p_d/\rho_\ell^D)$ times the expected list size
divided by $m$. Choose $\epsilon$ smaller than half both
positive decay exponents, ignoring a zero error term.
An optimal symmetric difference estimate has expected size
at most $2m$ and its improvement is at most twice its overlap.
For a second largest target apply the same argument without
the largest layer when the first inequality in
\eqref{eq:second} is reversed. When the second is reversed
the choice of $r_*$ in Corollary~\ref{cor:second} has the
same strict exponent slack.
\end{proof}

\section{At the boundary}\label{sec:boundary}

Stay in the model of Theorem~\ref{thm:largest} and suppose
\begin{equation}\label{eq:criticalmix}
   p/\rho^D\to c\in(0,\infty),\qquad
   \rho_d/\rho\to b\in(0,1].
\end{equation}
The case $b=0$ was treated in Theorem~\ref{thm:largest}.
A $d$-clique is \emph{isolated} if it shares no pair with
another $d$-clique. Put
\[
   \nu=b/c,\qquad \lambda=(1-b)^D/c,\qquad u=\exp(-D\nu).
\]

\begin{theorem}[Improvement over the empty estimate]\label{thm:criticalmix}
Under \eqref{eq:criticalmix},
\begin{align}
 \min(1,\lambda)-o(1)&\le\mathcal R
        \le\min\{1,1/c,1-u(1-\lambda)\}+o(1),\label{eq:crisk}\\
 \min\left\{u,\frac{L}{m(1+\lambda)}\right\}-o(1)
  &\le\mathcal L(L)\le
     \min\left\{1,\frac{L}{m(1+\lambda)}\right\}+o(1).
                                                        \label{eq:clist}
\end{align}
In particular, $\mathcal R\to1$ exactly when $c\le(1-b)^D$.
Listing isolated cliques in any order is asymptotically optimal
up to length $m u(1+\lambda)$, with additive error $o(1)$ in
the recovered fraction.
\end{theorem}

\subsection{Cliques through prescribed pairs}
From \eqref{eq:criticalmix} we have
\begin{equation}\label{eq:alt}
 \binom{n-2}{d-2}\rho^{D-1}\to\nu,\qquad
                     \rho\asymp n^{-2/(d+1)} .
\end{equation}
Thus the calculation of false cliques in
Section~\ref{sec:largest} gives $\E|\mathcal C|\sim m(1+1/c)$.

\begin{lemma}\label{lem:petals}
Let $B$ be a fixed graph on a bounded vertex set and
$P\subseteq B$ a set of its pairs. Add $B$ to an independent
observation $Y$. For $f\in P$, count $d$-cliques meeting
$V(B)$ in exactly the two ends of $f$. These counts converge
jointly to independent Poisson variables of mean $\nu$.
With probability tending to one, no new $d$-clique through
any of the specified pairs meets $V(B)$ in three or more
vertices. A new clique here means one not already in $B$.
\end{lemma}
\begin{proof}
For any fixed required graph $F$ the class argument of
Lemma~\ref{lem:separate} gives
$\Prob(F\subseteq Y)=O_F(\rho^{e(F)})$. Indeed a class on
$j$ vertices has mean $O(\rho n^{2-j})=O(\rho^{\binom j2})$
for $2\le j\le d$ by \eqref{eq:alt}. The bound is strict
in order for $2<j<d$. When $F$ contains no $d$-clique,
a class on $d$ vertices supplies fewer than $D$ required
pairs, so the probability is $(1+o(1))\rho^{e(F)}$
by the same proof.

Expand a fixed joint factorial moment as a sum over ordered
distinct candidate cliques at the indicated pairs. Suppose at
one step the new clique meets the vertices already exposed,
including $V(B)$, in $j\ge2$ vertices. There are $O(n^{d-j})$
choices and at least $D-\binom j2$ new required pairs.
Thus the contribution to the bound on any fixed pattern
of intersections has a factor at most
\begin{equation}\label{eq:rooted}
 O\big(n^{d-j}\rho^{D-\binom j2}\big)
                 = O\big(n^{(d-j)(2-j)/(d+1)}\big).
\end{equation}
Here we apply the probability estimate once to the union
of all required pairs outside $B$. We do not assume
independence of successive extensions. The factor vanishes
for $3\le j<d$. At the first exception to $j=2$, if $j=d$,
at least one new pair is needed. Indeed, so far each new
clique has attached to $B$ along a single pair with otherwise
fresh vertices. Every $d$-clique in this union is either
inside $B$ or one of those already chosen. This gives an
extra $O(\rho)$ at the first exception. The same argument
for one new clique proves the last assertion of the lemma.

It remains to count $h$ cliques whose vertices outside their
attachment pairs are fresh. The graph of the required pairs
outside $B$ has no $d$-clique, since each attachment pair
has been omitted and there are no edges between different
sets of fresh vertices. The contribution is therefore
\[
       (1+o(1))\left(\binom{n-2}{d-2}\rho^{D-1}\right)^h
                                    \longrightarrow\nu^h .
\]
These are the joint factorial moments claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criticalmix}]
For a $d$-set $T$ let $C_T^-$ be the event that its pairs
are covered by layers smaller than $d$ alone. If $b<1$,
the proof of \eqref{eq:tvtrue}, applied to those layers
as suppliers, gives
\[
 \Prob(C_T^-)\sim(1-b)^D\rho^D,\qquad
      (Y\mid E_T^c,C_T^-)\simeq(Y\mid E_T).
\]
Indeed, every contributing size $s<d$ with positive limiting
share satisfies \eqref{eq:cliquecondition} for $\ell=s$
or equals two. When $b=1$, every two-vertex class from
smaller layers has mean $o(\rho)$ and the other classes
are negligible by the strict bounds above. Thus
$\Prob(C_T^-)=o(p)$, which suffices in that case.

Let $A$ be any estimate consisting of compatible candidates.
Sum over $T$ the contributions to $\E|A|$ from $E_T$ and
from $E_T^c\cap C_T^-$. Uniformly in $A$ this gives
\begin{equation}\label{eq:criticalcompare}
       \E|A|/m\ \ge\ (1+\lambda)\E|A\cap X_d|/m-o(1).
\end{equation}
For an estimate confined to the isolated cliques $\mathcal I$
this is equality up to $o(1)$. A false isolated clique can
have no supplier of size $d$, since that would be another
$d$-clique sharing a pair. The inequality implies the two
converse bounds, using $\E|A\cap X_d|\le m$.

We have $|\mathcal I\cap X_d|/m\to u$ in $L^2$.
Indeed, given one true $T$, apply Lemma~\ref{lem:petals}
to its clique to see that the probability of isolation
tends to $u$. Given two disjoint true sets, apply it to
their union to obtain $u^2$ for joint isolation. Intersecting
distinct sets form an $O(1/n)$ fraction of ordered pairs
of sets, and the diagonal contributes $1/m$ at most.
Equality in \eqref{eq:criticalcompare} for $\mathcal I$
restricted to any event measurable from $Y$ now gives
$|\mathcal I|/m\to (1+\lambda)u$ in $L^1$. To see this,
use the events on which this normalized count is above
and below its proposed limit. Taking up to $L$ isolated
candidates proves the lower bound in \eqref{eq:clist}.
Taking none, all compatible cliques, or just the isolated
cliques proves the upper bound in \eqref{eq:crisk}.
\end{proof}

\subsection{The neighborhood of a true clique}
Form a bipartite graph with the $d$-cliques of $Y$ on one
side and their constituent pairs on the other, joined by
incidence. Mark each clique as true or false. Define a
random rooted tree $\mathcal T$ of this kind, with root a
true clique and with $D$ pair children at the root. Each
other clique has $D-1$ pair children. Independently at each
pair, generate the following clique children.
\begin{itemize}
\item There are Poisson$(\nu)$ false children.
\item If the parent is false, there is also a true child
with probability $b$, independently of the false children.
If the parent is true, there is no other true clique there.
\end{itemize}

\begin{lemma}\label{lem:local}
Given a fixed true $d$-set, its marked incidence neighborhood
to any fixed depth converges in distribution to the corresponding
part of $\mathcal T$. For two disjoint prescribed true sets
the limiting neighborhoods are independent copies.
\end{lemma}
\begin{proof}
Pass to a subsequence with $\rho_s/\rho\to b_s$ for every
size, so $b_d=b$. Use breadth-first order, processing each pair
only once. Start from the prescribed root or roots.
At a processed pair list the new false cliques, excluding
its parent. Each introduces $d-2$ fresh vertices.
At each of the other $D-1$ pairs of a new false clique
specify a single supplier of size $s$ with $s-2$ fresh
vertices. A supplier of size $d$ is a true neighbor, while a
smaller supplier is retained only for the probability calculation.
If a pair already has a specified true supplier, processing
it still lists the additional false cliques. Order each
fresh vertex set internally by its labels and use independent
uniform orders on the lists of new false cliques.

Consider a fixed finite history stopped after a fixed depth,
including the suppliers of all pairs just introduced by
false cliques. Let $j_f$ be the numbers of new false cliques
at the processed pairs $f\in P$, let $h=\sum_f j_f$ and let
$k_s$ count the specified suppliers of size $s$. Thus
$\sum_s k_s=h(D-1)$. In the union $B$ of the roots, listed
cliques and supplier graphs, every pair is covered by exactly
one prescribed supplier or root. The only $d$-cliques in $B$
are the roots, the listed false cliques and the size-$d$
suppliers. Indeed each attachment along a pair has no
further edges to earlier vertices.

Sum over disjoint fresh labels, requiring the specified
suppliers to be selected. Including the order factors gives
\[
  (1+o(1))\frac{\binom{n-2}{d-2}^{h}}{\prod_{f\in P}j_f!}
       \prod_s\left(\binom{n-2}{s-2}p_s\right)^{k_s}
     \longrightarrow \frac{\nu^h\prod_s b_s^{k_s}}
                                {\prod_{f\in P} j_f!}
\]
by \eqref{eq:alt}. Given these selections the observation
has the law of $B\cup Y$ with an independent $Y$. The
probability of any further supplier at a pair of $B$ is
$O_B(\rho)$. By Lemma~\ref{lem:petals} the probability of
no further candidate through the processed pairs tends to
$\exp(-\nu |P|)$. These restrictions make the histories
disjoint, since all suppliers and the ordered lists at
processed pairs are then determined by the realization
and the auxiliary orders. The resulting probabilities
converge to the products of the stated Poisson probabilities
and the supplier probabilities $b_s$. At each fixed depth
these sum to one over finite histories, so exceptional
histories have probability $o(1)$. Forgetting the sizes
below $d$ leaves only $b$, independently of the subsequence.
\end{proof}

\subsection{Exact limiting risk for finite components}
Suppose $0<b<1$. Consider the two types of pairs according
as their parent is true or false. The mean matrix from pairs
to the next generation of pairs in $\mathcal T$ is
\[
             (D-1)\begin{pmatrix}0&\nu\\ b&\nu\end{pmatrix}.
\]
In particular the tree is almost surely finite if
\begin{equation}\label{eq:finitebranch}
                  (D-1)\nu\big(1+(D-1)b\big)<1,
\end{equation}
since the spectral radius is less than one and the expected
generation sizes decay geometrically.

For a finite realization forget the truth marks. Give each
subfamily of cliques with no shared pair probability
proportional to $z^j$, where $j$ is its size and
$z=c/(1-b)^D$. Let $Q$ be the probability that this subfamily
contains the root. This calculation on an unmarked tree
uses the distribution of the tree \emph{rooted at a true
clique}.

\begin{theorem}\label{thm:localrisk}
For $0<b<1$ under \eqref{eq:criticalmix} and
\eqref{eq:finitebranch}, we have
\begin{align}
 \mathcal R&\longrightarrow \E\min\{1,(1-Q)/Q\},
                                                   \label{eq:treerisk}\\
 \mathcal L(L)&=\min_{0\le a\le1}
       \left\{\frac{aL}{m}+\E(1-a/Q)_+\right\}+o(1)
                                                   \label{eq:treelist}
\end{align}
uniformly in $L$. The expectations can be approximated by
truncating the tree, with error at most the probability it
reaches the truncation depth.
\end{theorem}

\begin{proof}
We first show why observations outside a bounded component
cannot substantially change the answer. Write $\pi_Y(x)$
for the posterior mass of the family $x$ of $d$-sets.
For $T\in\mathcal C$ put
\[
 \epsilon_T=\sum_{x\subseteq\mathcal C\setminus\{T\}}
 \left|\pi_Y(x\cup\{T\})-z\,\mathbf1_{\{x\perp T\}}\pi_Y(x)\right|,
\]
where $x\perp T$ means that no member shares a pair with $T$.
Then
\begin{equation}\label{eq:localratio}
              \E\sum_{T\in\mathcal C}\epsilon_T=o(m).
\end{equation}
Indeed, for a fixed $T$, the two measures on
$(Y,X_d\setminus\{T\})$ in this comparison are the joint
law restricted to $E_T$ and $z$ times the law restricted to
$E_T^c\cap C_T$ with no true neighbor of $T$. In the latter
event $C_T$ can be replaced by $C_T^-$. Conditional on
$E_T^c\cap C_T^-$ the probability of a true neighbor is
$O(\rho_d)$ by independence. The insertion comparison for
the smaller layers in the proof of
Theorem~\ref{thm:criticalmix} continues to hold if the entire
family $X_d\setminus\{T\}$ is revealed, since this family
is independent of those layers and is added last. The two
masses are $p$ and $(1+o(1))p$. Their $L^1$ distance is
$o(p)$, giving \eqref{eq:localratio}.

For a component with at most $K$ cliques, sum out the other
components in these relations. The residual at each clique
can only decrease by the triangle inequality. A configuration
with a shared pair has mass at most the sum of the residuals
in that component, by taking a conflicting clique for $T$.
For a configuration of $j$ cliques with no shared pair, delete
one clique at a time. Its mass differs from $z^j$ times the
empty mass by at most $O_{z,K}(1)$ times the same sum.
Normalizing and summing over at most $2^K$ configurations
shows that the component law is within this order of error
of the stated law with weights $z^j$. Thus on such components
the sum of the absolute errors of the single-clique marginals
is $o(m)$ in expectation for fixed $K$.

Let $q_T=\Prob(E_T\mid Y)$. For any fixed continuous
$w:[0,1]\to[0,1]$ we now have
\begin{equation}\label{eq:rootlln}
       \frac1m\sum_{T\in X_d}w(q_T)\longrightarrow \E w(Q)
                                      \quad\text{in }L^1 .
\end{equation}
On components of size at most $K$ use the marginal estimate
and uniform continuity to replace $q_T$ by the value computed
from the component alone. The normalized sum so obtained,
with larger components omitted, converges in $L^2$ by
Lemma~\ref{lem:local}, using two disjoint roots as in the
isolation calculation. A component of size at most $K$ can
be recognized at bounded depth. The expected omitted fraction
tends to the probability that $\mathcal T$ has more than
$K$ cliques, which vanishes as $K\to\infty$.

Condition \eqref{eq:rootlln} on $Y$. With
$w(x)=\min(1,(1-x)/x)$ this yields \eqref{eq:treerisk}
by the optimal decision at each clique. With
$w(x)=(1-a/x)_+$ it gives $L^1$ convergence of
$m^{-1}\sum_{T\in\mathcal C}(q_T-a)_+$ to $\E(1-a/Q)_+$.
In both choices use the continuous extension at zero for
each fixed $a$. The latter convergence holds in expected
supremum norm over $a\in[0,1]$ by monotonicity and a finite
grid, since $Q>0$ and the limit is continuous. The sum of
the largest $L$ posteriors, padded by zeros, is the minimum
of $aL+\sum_T(q_T-a)_+$ over this interval, proving
\eqref{eq:treelist}.
\end{proof}

\begin{example}[Edges and triangles]\label{ex:treeprob}
Take $p_2=(3/16)n^{-1/2}$ and $p_3=(1/16)n^{-3/2}$.
Then $D=3$, $\rho\sim n^{-1/2}/4$, $b=1/4$, $c=4$,
$\nu=1/16$ and $z=256/27$. Returning all triangles has
limiting risk $1/4$. The value of
\eqref{eq:treerisk} satisfies
\begin{equation}\label{eq:decimalrisk}
              0.1962<\E\min\{1,(1-Q)/Q\}<0.1968 .
\end{equation}

Here are details for reproducing the numerical bounds.
At a clique, let $R$ be the odds of inclusion using its
descendants. For each child pair $f$, at most one of its
clique children $i$ can be included. Taking the ratio of
the two partition sums at the clique gives
\[
                R=z\prod_f(1+\sum_{i\text{ at }f}R_i)^{-1}.
\]
Thus the root loss is $\min(1,1/R)$. In a tree of $k$ cliques
there are $2k+1$ pairs, so the exponential in the probability
of each history is $e^{-(2k+1)\nu}$. After removing that
factor all weights are rational. The file
\texttt{anc/checks.py} sums the probabilities and losses
up to $k=10$ by the recursion. Taylor polynomials of degrees
21 and 20 bound each exponential from below and above.
The missing probability is less than $0.00048$, and the
uncomputed loss is between zero and this probability.

The same coefficients are checked by enumerating the
$10\,849$ unmarked rooted tree shapes through size ten.
For a fixed ordering of pair slots and of all clique
siblings, an admissible marking with the root true and
$s$ true cliques has probability, after removal of the
exponential,
\[
       \frac{\nu^{k-1}(1-b)^{2k-2}}{\prod_f j_f!}\,z^{s-1},
\]
where $j_f$ now counts \emph{all} clique children at $f$.
Indeed a true child replaces one Poisson child by a
Bernoulli success in a uniform position, and the
$2k+1-3s$ pairs without true suppliers contribute $1-b$
each. Sum over distinct orders and use the smaller of
the two partition sums with root included or excluded
to compute the weighted loss. Both calculations agree
exactly before the exponential factors are restored.
\end{example}

\subsection{When the largest layer supplies almost every pair}
Define
\begin{equation}\label{eq:peelpoint}
         a_D=\min_{0<x<1}
                    \frac{-\ln(1-x)}{x^{(D-1)^2}} .
\end{equation}
The minimum exists since the function tends to infinity at
both endpoints. The following bounds leave a gap between
two constants.

\begin{theorem}\label{thm:peeling}
Suppose \eqref{eq:criticalmix} holds with $b=1$. If
$1/c<a_D$ then $\mathcal R\to0$. If $1/c>\ee^{D-1}$
then $\liminf\mathcal R>0$.
\end{theorem}

For triangles alone with $p_3=A n^{-3/2}$ the parameter
$1/c$ equals $A^2$. Here $3.5089<a_3<3.5090$. Indeed, set
$y=-\ln(1-x)$ in \eqref{eq:peelpoint}. Differentiation gives
$e^y=1+4y$ with a unique positive solution, and
$a_3=y(1+1/(4y))^4$. The interval follows by bounding $y$
between $2.3366629$ and $2.3366630$ using the exponential series.

The first bound uses a peeling procedure.
Related peeling methods have been studied for perfect
matchings planted in independent random hypergraphs, see
Villani and Yang \cite{vy}. In our case each possible
matching edge is a clique in the same observed graph.
We justify the local calculation for these dependent
candidates.

\begin{proof}
Start with the set of all $d$-cliques. In each round accept
every remaining clique that contains a pair in no other
remaining clique. Then delete the accepted cliques and all
cliques sharing a pair with any of them. The output is the
union of the lists accepted in the rounds performed.

Apply Lemma~\ref{lem:local} with $b=1$.
In this limiting incidence tree every pair has exactly one
true supplier. Before a false clique is deleted it prevents
the true supplier at each of its pairs from being forced
by that pair. No false clique is accepted. A pair of a true
clique remains contested at the start of round $i$ if at
least one of its false competitors has survived $i-1$
rounds. For such a competitor, the $D-1$ true suppliers
at its other pairs must each avoid being forced by their
$D-1$ further pairs. Thus the probabilities in the branches
away from the root obey
\[
    z_0=1,\qquad z_i=1-\exp\{-\nu z_{i-1}^{(D-1)^2}\}.
\]
The probability that the root has not been accepted after
$i$ rounds is $z_i^D$. The decisions depend on bounded
depth for fixed $i$, so the normalized expected number
missed tends to this value.

To control erroneous acceptances in the finite graph, let
$A_0$ count the pairs contributed by smaller layers with
multiplicity, and let $B_0$ count the incidences of true
$d$-sets at pairs with at least two such suppliers.
Both expectations are $o(m)$ by $b=1$ and the binomial
second factorial moment at a pair. If $R_i$ counts true
cliques deleted without acceptance through round $i$ and
$F_i$ counts false acceptances in that round, then
\[
 F_i\le A_0+D R_{i-1},\qquad
 R_i\le R_{i-1}+B_0+D F_i,\qquad R_0=0 .
\]
Indeed a falsely forced clique needs its own forcing pair
with no remaining true supplier. A previously accepted
supplier would already have deleted that clique. Conversely
a deleted true clique at a singly supplied pair can be
lost there only to a false acceptance. This proves that
the expected number of false acceptances is $o(m)$ for
fixed $i$. For $\nu=1/c<a_D$ the recursion decreases to
zero, proving the first assertion by letting $i\to\infty$
after $n\to\infty$.

For the converse let $Y_d$ be the projection of layer $d$
alone. Adding independent noise can only decrease information.
Writing $h_2$ for binary entropy, we obtain
\begin{align*}
 \frac{\Ent(X_d\mid Y)}m
 &\ge \frac{N h_2(p)-\binom n2 h_2(1-e^{-\rho_d})}{m}\\
 &=\log(1/c)-(D-1)\log\ee+o(1).
\end{align*}
Here we used $\Ent(Y_d)\le\binom n2 h_2(1-e^{-\rho_d})$,
$\binom n2\rho_d=Dm(1+O(p))$ and $\rho_d\sim\rho$.
Given $Y$, an optimal estimate can be confined to
$\mathcal C$. Encoding the error subset of $\mathcal C$ by
its indicators and using concavity gives
\[
 \Ent(X_d\mid Y)\le \E|\mathcal C|\,
            h_2\left(\frac{m\mathcal R}{\E|\mathcal C|}\right).
\]
Since $\E|\mathcal C|/m\to1+1/c$, a positive lower bound
on entropy per true set precludes vanishing risk.
\end{proof}

\section{Recovery from a union or a degree vector}\label{sec:recovery}

We now seek information about a typical true set. This will
allow arbitrary set systems in place of the cliques in
Section~\ref{sec:largest}. Let
$\mathcal A$ be a nonempty family of $N$ distinct nonempty
subsets of a finite set $V$, each of size at most $k$.
Retain a random subfamily $X$. Either retain the sets independently,
with probabilities $p_A>0$, or choose a uniform subfamily of
size $m$, so $p_A=m/N$. In both cases $m=\sum_A p_A>0$.
Write $U=\bigcup_{A\in X}A$ and $D=\sum_{A\in X}\mathbf1_A$.
We observe any function $Y$ of $D$ that determines $U$.
For $\varnothing\ne B\subseteq A\in\mathcal A$ put
\begin{equation}\label{eq:gap}
 d_B=\sum_{T\supseteq B}p_T,\qquad
 s(A)=\min_{\pi\vdash A}\sum_{B\in\pi}\log_+(1/d_B),\qquad
 g(A)=\log(1/p_A)-s(A).
\end{equation}
Here $T\in\mathcal A$, the minimum ranges over partitions into
nonempty blocks, and $\log_+ x=\max(0,\log x)$. Let $\Bell(k)$
be the number of partitions of a $k$-set.
The one-block partition gives $g(A)\ge0$.

Let $q_A(Y)=\Prob(A\in X\mid Y)$ and define a probability law
on a true set and its observation by
\[
        \E_* f(A,Y)=m^{-1}\E\sum_{A\in X} f(A,Y).
\]
Thus $A$ has mass $p_A/m$ and, given $A$, the observation
has law $P_{Y\mid A\in X}$. The next estimate has no factor
depending on $|V|$ or the smallest $p_A$.

\begin{theorem}[Posterior probabilities]\label{thm:posterior}
In either sampling model,
\begin{align}
 \E_*\big|-\log q_A(Y)-g(A)\big|&\le 7k\log(2k),\label{eq:posterior}\\
 \Ent(Y)&=\sum_A p_A s(A)+O(mk\log(2k)).\label{eq:union}
\end{align}
\end{theorem}
\begin{proof}
Choose a minimizing partition for each $A$ and record the
number of occurrences of each block $B$ among the retained
sets. The counts determine $D$. Bound their entropy by
their expected negative log probability under independent
geometric laws with mass $(1-z_B)z_B^i$ at $i\ge0$, where
$z_B=(2k)^{-|B|}\min(1,d_B)$. Each retained $A$ contributes
$|A|\log(2k)+s(A)$ from the powers of $z_B$. Since
$\sum_{|B|=j}d_B\le m\binom{k}{j}$, the total normalization
cost is at most $2\sum_B z_B\le2m$ by $z_B\le1/2$. Thus
\[
           \Ent(Y)\le\sum_A p_A s(A)+m(k\log(2k)+2).
\]
Call $A$ compatible if $A\subseteq U$. For any $h$ distinct
sets the probability of retaining them all is at most the
product of their marginals. In the fixed-size case this follows
by multiplying the successive conditional probabilities
$(m-i)/(N-i)$ for $0\le i<h\le m$, with probability zero
for $h>m$. Assign each point of $A$ to a retained set that
supplies it. Group points with a common supplier, discard blocks with $d_B\ge1$, and sum over
distinct suppliers for the other blocks. Bounding the resulting
sum of products by a product of sums gives
\begin{equation}\label{eq:unioncomp}
              \Prob(A\subseteq U)\le \Bell(k)2^{-s(A)}.
\end{equation}
For $Z=\log(q_A(Y)/p_A)-s(A)$, Bayes' rule gives
\[
 \E[2^{-Z}\mid A\in X]=2^{s(A)}\Prob(q_A(Y)>0)\le\Bell(k)
\]
for each fixed $A$, since $Y$ determines $U$.
Hence $\E_* Z\ge-\log\Bell(k)$ and
$\E_* (-Z)_+\le\log(1+\Bell(k))$.

Let $I_A=\mathbf1_{\{A\in X\}}$ and
$\Delta=\sum_A\Ent(I_A)-\Ent(X)$. This is zero under independence
and at most $m\log\ee$ for a uniform subfamily, by
$\binom Nm\ge(N/m)^m$. Conditional subadditivity yields
\begin{align*}
 m\E_*Z+\sum_A p_A s(A)
 &=\sum_A p_A\KL(P_{Y\mid A\in X}\Vert P_Y)\\
 &\le\sum_A\MI(I_A;Y)\le\Ent(Y)+\Delta .
\end{align*}
This proves the lower bound in \eqref{eq:union}. For
\eqref{eq:posterior} use
$\E_*|Z|=\E_* Z+2\E_*(-Z)_+$, the entropy upper bound and
$\Bell(k)\le k^k$.
\end{proof}

\subsection{The optimal fraction found by a list}
For a positive integer $L$ let
$\rho_L=m^{-1}\max \E|\widehat X(Y)\cap X|$ over lists of
at most $L$ candidates. Set $\lambda=\log(L/m)$ and
$F(x)=m^{-1}\sum_{g(A)\le x}p_A$.

\begin{corollary}\label{cor:list}
For $u>0$,
\begin{align}
 \rho_L&\ge F(\lambda-u)-\Bell(k)2^{-u}-m^{-1/2},\label{eq:listlo}\\
 \rho_L&\le F(\lambda+u)+14k\log(2k)/u+2^{-u/2}.\label{eq:listhi}
\end{align}
The term $m^{-1/2}$ may be omitted at fixed sample size.
Along any sequence with bounded $k$ and $m\to\infty$,
\[
 \rho_L\to0\quad\Longleftrightarrow\quad
 g(A)-\log(L/m)\to+\infty\ \text{in probability under }p_A/m .
\]
\end{corollary}
\begin{proof}
List compatible candidates in order of increasing $g(A)$.
By \eqref{eq:unioncomp} the expected number with
$g(A)\le\lambda-u$ is at most $\Bell(k)L2^{-u}$.
On overflow we may lose $|X|$ true candidates. Use Markov's
inequality and $\E\big||X|-m\big|\le\sqrt m$ to get
\eqref{eq:listlo}. For the upper bound, a true candidate with
$g(A)>\lambda+u$ either has $|Z|>u/2$ or has posterior at
most $m2^{-u/2}/L$. Apply \eqref{eq:posterior} to the first
event. For the second, sum the posteriors of such guesses
conditionally on $Y$. This gives \eqref{eq:listhi}.

The upper bound implies sufficiency by sending $u$ to infinity
after taking the limit superior. Conversely, if a positive
mass has $g(A)\le\lambda+C$ on a subsequence for some fixed
$C$, choose $u$ large and then an integer $b$ with
$\log b\ge C+u$. By \eqref{eq:listlo}, $\rho_{bL}$ is
bounded away from zero there. Splitting a list into $b$
parts gives $\rho_L\ge\rho_{bL}/b$.
\end{proof}

For an unrestricted estimator, the minimum of
$\E|\widehat X\mathbin{\triangle} X|/m$ is attained by
selecting candidates with $q_A(Y)\ge1/2$. Its improvement
over returning the empty set is at most
$\Prob_*(q_A(Y)\ge1/2)$. By \eqref{eq:posterior} this tends
to zero if $g(A)\to+\infty$ in probability and $k$ is bounded.

\subsection{Higher shadows}
Take all $d$-sets $T$ of $[n]$ as potential hyperedges.
Each yields a set $A_T=\binom Tr$ of $k=\binom dr$ atoms,
where $2\le r<d$ are fixed. Thus $U$ is the usual $r$-shadow
and $D$ records the number of hyperedges through each $r$-set.
Use equal marginals $p=m/\binom nd$ in either model.

\begin{theorem}[Shadow threshold]\label{thm:shadow}
Put $\alpha=r-(d-r)/(k-1)$. For $m=o(n^\alpha)$ the minimum
expected symmetric difference divided by $m$ tends to zero.
For $n^\alpha=o(m)$ and $m=o(n^d)$ it tends to one, and every
list of size $O(m)$ recovers a vanishing expected fraction.
If $m\to\infty$ and $m=O(n^\alpha)$ then
$\liminf\rho_{\lceil m\rceil}>0$.
More precisely, uniformly in $T$ and $m$,
\begin{equation}\label{eq:shadowgap}
 g(A_T)=\min\big\{(k-1)\log_+(m/n^\alpha),\,
                               \log(n^d/m)\big\}+O_d(1).
\end{equation}
\end{theorem}
\begin{proof}
A block $B$ involving $v_B$ vertices has
$d_B=p\binom{n-v_B}{d-v_B}\asymp_d m n^{-v_B}$.
Convexity of $\binom vr$ on the integers from $r$ to $d$ gives
\[
 v_B-r\ge (|B|-1)(d-r)/(k-1),\qquad
 \sum_{B\in\pi}v_B\ge d+(|\pi|-1)\alpha .
\]
Consider the sum of the unclipped charges $v_B\log n-\log m$.
Its lower bound is affine in $|\pi|$ and attained at both
endpoints by the one-block and singleton partitions. Thus the
smaller endpoint is optimal for $m\le n^r$. For $m>n^r$ the
singleton partition gives zero after clipping. This proves
\eqref{eq:shadowgap}. The impossibility conclusions follow from
Corollary~\ref{cor:list} and the observation following it.
The last assertion on lists follows by the same splitting
argument since $g$ is bounded above.

For the other direction return every compatible $A_T$. If $T$
is false, at least two distinct suppliers are needed since any
single supplier covering $A_T$ equals $T$. Summing over the
partitions with $h\ge2$ blocks as in \eqref{eq:unioncomp} gives
an expected number of false candidates at most
\[
                    O_d\left(m\sum_{h=2}^k
                                  (m/n^\alpha)^{h-1}\right).
\]
There are no misses.
\end{proof}

\subsection{Overlapping coordinate projections}
Take potential rows $x\in[n]^d$ and fix nonempty proper
subsets $J_1,\ldots,J_k$ covering $[d]$. Now $A_x$ consists
of the pairs $(j,x_{J_j})$. Use common marginal $p=m/n^d$.
For $B\subseteq[k]$ put $v_B=|\bigcup_{j\in B}J_j|$.
Call $I$ spanning if $v_I=d$.

\begin{corollary}\label{cor:masks}
In either sampling model the conclusions of
Theorem~\ref{thm:shadow} about symmetric difference and lists
hold with $\alpha$ replaced by
\begin{equation}\label{eq:mask}
 \theta=\max_{I\ {\rm spanning}}
 \min_{\substack{\pi\vdash I\\|\pi|\ge2}}
           \frac{\sum_{B\in\pi}v_B-d}{|\pi|-1}.
\end{equation}
\end{corollary}
\begin{proof}
The charge for $B$ is $(v_B\log n-\log m)_+$. In particular
\[
 s(A_x)=\max_{I\subseteq[k]}\ \min_{\pi\vdash I}
               \sum_{B\in\pi}(v_B\log n-\log m)
\]
with empty sum zero. Restricting a partition to $I$ and
dropping the positive parts cannot increase the sum. Equality
holds by taking $I$ to be the indices with strictly positive
singleton charge, and extending an optimal partition of $I$
by singletons.

For $m>n^\theta$, subtract this display from $\log(n^d/m)$.
The empty $I$ gives the gap $\log(n^d/m)$, a nonempty
nonspanning $I$ gives at least $\log n$ by its one-block
partition, and a spanning $I$ gives at least $\log(m/n^\theta)$
by \eqref{eq:mask}. Thus the gap diverges in the asserted
impossibility regime. On the other hand, take $I$ attaining
the outer maximum in \eqref{eq:mask}. Using just these columns
gives $g(A_x)\le(k-1)\log_+(m/n^\theta)$ by the display.
Any single supplier of all these projections must be $x$.
The count of false candidates in the proof of
Theorem~\ref{thm:shadow} applies with this $I$ and $\theta$.
\end{proof}

For instance the two masks $12,23$ on three coordinates give
$\theta=1$. Adding $13$ raises it to $3/2$. If the three
masks are $1,12,23$, the minimum for all three is $1$.
In general the outer maximum matters. For masks
$1,12,23,13$ the partition into a singleton and the other
three gives a bound of $1$ using all four, whereas the last
three alone still give $3/2$.

\section{The information in separate column multisets}\label{sec:multisets}

We turn from recovery to counting. The encoding and the
compatibility estimate of Theorem~\ref{thm:posterior} extend
to a fixed number of draws with repetitions. In this setting
we can compare arbitrary dependence with independence.

Let $E\subseteq X_1\times\cdots\times X_k$ be finite and nonempty.
From $m$ rows of $E$ we retain only the multiset of entries
in each column. Call this record $Y$ and write $N_m(E)$
for the size of its range. For $e\in E$ let $e_J$ denote its
projection onto $\varnothing\ne J\subseteq[k]$. For a probability
measure $\mu$ on $E$ put $\mu_J(v)=\mu\{e:e_J=v\}$. Define
\begin{equation}\label{eq:score}
 s_m(e;\mu)=\min_{\pi\vdash[k]}
       \sum_{J\in\pi}\log_+\frac{1}{m\mu_J(e_J)},\qquad
 W_m(\mu)=\sum_{e\in\supp\mu}\mu(e)s_m(e;\mu).
\end{equation}
Here $\log_+ r=\max(0,\log r)$, a zero mass has infinite
charge, zero times infinity counts as zero, and the minimum is over partitions into nonempty
blocks. The single block $[k]$ shows that
$W_m$ extends continuously to the entire probability simplex.

\begin{theorem}[Column records]\label{thm:multisets}
Suppose the average row law is $\mu$. For arbitrary
dependence among the rows,
\begin{equation}\label{eq:upper}
             \Ent(Y)\le m W_m(\mu)+m(k\log(2k)+2).
\end{equation}
For independent rows, even with different laws,
\begin{equation}\label{eq:lower}
             \Ent(Y)\ge m W_m(\mu)-m\log \Bell(k) .
\end{equation}
In particular,
$\log N_m(E)=m\max_\mu W_m(\mu)+O(mk\log(2k))$.
\end{theorem}

\subsection{A description by blocks}
The upper bound admits additional freedom. Assign nonnegative
numbers $p_J(v)$ to all block values, and use them in place of
$\mu_J(v)$ in \eqref{eq:score}, writing $s_m(e;p)$.
These numbers need not be consistent marginals. If
$\sum_v p_J(v)\le L$ for every $J$, then
\begin{equation}\label{eq:code}
 \Ent(Y)\le m\sum_e\mu(e)s_m(e;p)+mk\log(2k)+2Lm ,
\end{equation}
with the sum restricted to $\supp\mu$.

\begin{proof}
We may assume that all rows of positive probability have
finite charge. For each choose a minimizing partition in
advance. Record the counts $Z_{J,v}$ of its blocks
$(J,v)$ over the sample. The vector $Z$ determines $Y$ by
projecting each recorded block onto its columns. Set
\[
             q_{J,v}=(2k)^{-|J|}\min(1,mp_J(v)).
\]
Use the product probability distribution on counts with
individual masses $(1-q_{J,v})q_{J,v}^{\,r}$ at $r\ge0$.
A zero parameter corresponds to a count identically zero.
The entropy of $Z$ is at most its expected negative log
probability under this distribution, by nonnegativity of
relative entropy. Each row $e$ contributes
$k\log(2k)+s_m(e;p)$ through its blocks. Since $q_{J,v}\le1/2$,
the remaining contribution is at most
\[
   \sum_{J,v} -\log(1-q_{J,v})
       \le 2\sum_{J,v}q_{J,v}
       \le 2Lm\big((1+1/(2k))^k-1\big)\le2Lm .
\]
This proves \eqref{eq:code}. Take $p_J=\mu_J$ for
\eqref{eq:upper}.
\end{proof}

\subsection{How much does the output reveal about a draw?}
\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:multisets}]
Write $X_i$ for the independent draws, with laws $\mu_i$.
For fixed $e$, let $C_e$ be the event that every entry of $e$
occurs in its own column of the record. Assign to each column
one draw supplying the prescribed value. Columns supplied by
the same draw form a block. For any fixed partition $\pi$ the
probability of such an assignment is at most
\[
                    \prod_{J\in\pi}\min(1,m\mu_J(e_J)).
\]
Indeed, discard the constraints on blocks with
$m\mu_J(e_J)\ge1$. Assign distinct draws to the remaining
blocks and use independence. The sum of these products of
probabilities can only increase if we drop the distinctness
restriction in the sum, giving one factor
$\sum_i(\mu_i)_J(e_J)=m\mu_J(e_J)$ per remaining block.
Consequently
\begin{equation}\label{eq:compatible}
                         \Prob(C_e)\le \Bell(k)\,2^{-s_m(e;\mu)} .
\end{equation}

The conditional law of $Y$ given $X_i=e$ is supported on
$C_e$. Its relative entropy with respect to the unconditional
law of $Y$ is at least $-\log\Prob(C_e)$, by conditioning the
latter law on that event. Thus
\[
 \MI(X_i;Y)\ge\sum_e\mu_i(e)s_m(e;\mu)-\log \Bell(k).
\]
Independence and conditional subadditivity give
$\Ent(Y)=\MI(X_1,\ldots,X_m;Y)\ge\sum_i\MI(X_i;Y)$.
Summing proves \eqref{eq:lower}. For the cardinality assertion
apply \eqref{eq:upper} to one representative per record,
chosen uniformly over the records, and \eqref{eq:lower}
to independent rows with a common maximizing law.
\end{proof}

\subsection{Why the charge is local}
\begin{example}\label{ex:rectangles}
A tempting simplification replaces each $\mu_J(e_J)$ by the
largest atom of that marginal. Even if we optimize the resulting
score over all laws, the loss per draw can be unbounded.

Take $m$ rectangles $U_i\times V_i$ with disjoint first
projections and disjoint second projections. Set
\[
        |U_i|=m2^i,\qquad |V_i|=m2^{m-i},\qquad
        D=|U_i||V_i|=m^2 2^m,\qquad 1\le i\le m .
\]
For their union $E$, selecting one row per rectangle already
gives $D^m$ records. Under the uniform law each row has
score $\log D$ since both partitions give that value.
In fact $\log N_m(E)=m\log D+O(m)$ by counting multisets
of $m$ rows from $mD$ choices.

Let $\alpha,\beta$ be the two largest marginal atom sizes for
an arbitrary law. Then
\[
 1\le\sum_{i=1}^m\min(\alpha|U_i|,\beta|V_i|)
                   \le4\sqrt{\alpha\beta D},
\]
by summing two geometric progressions on the two sides of
their crossing. If $m\alpha,m\beta\le1$, the modified charge
for the singleton partition is at most $\log(16D/m^2)$.
If one exceeds one, the other column has at most $2D/m$
values, giving the same bound. Hence the simplification loses
at least $2\log m-4$ bits per row. Here
$\log m=\log\log |E|+O(1)$.
\end{example}

\begin{proposition}[Dependence on the number of columns]\label{prop:paired}
For every even $k\ge4$ and $m\ge1$ there is a law $\mu$ on
$k$-tuples such that, for independent draws of this law,
\[
       \Ent(Y)-m W_m(\mu)\ \ge\
                       \tfrac14 mk\log k-O(mk).
\]
Thus the order of the error in \eqref{eq:upper} is necessary
even for independent rows.
\end{proposition}
\begin{proof}
Put $k=2r$ and $L=(mk)^4$. With probability $1/2$ use a
uniform label from $[L]$ in all $k$ columns. Otherwise
choose a uniform perfect matching of the columns and assign
distinct uniform labels to its $r$ pairs without replacement.
Each constant row has probability $1/(2L)$. For a matching
row, each observed pair of equal entries has probability
at least $1/(2L)$ in its two-column projection because of
the constant rows. Use the one-block partition in the first
case and the matching in the second to get
\[
                  W_m(\mu)\le\frac{r+1}{2}\log(2L/m).
\]
On the other hand the row itself determines which case
occurred and, in the second case, determines the matching.
With $P_k=k!/(2^r r!)$ and $(L)_r=L(L-1)\cdots(L-r+1)$,
\[
         \Ent(X_1)=1+\tfrac12\log L+
                      \tfrac12\log\big(P_k(L)_r\big).
\]

Except on an event of probability at most $(mk)^2/L$,
different rows use disjoint labels. On this good event each
distinct label in the record can be assigned to a row in
at most $m$ ways. These assignments recover the ordered
draws, since every occurrence of a label belongs to the
same row. The expected number of labels used, counting once
per row, is $m(r+1)/2$. On the exceptional event at most
$m^{mk}$ assignments of the individual occurrences are
needed. Recording also the event indicator gives
\[
     \Ent(X_1,\ldots,X_m\mid Y)
       \le 1+\tfrac{m(r+1)}2\log m+
                        \frac{(mk)^2}{L}mk\log m .
\]
Subtract this from $m\Ent(X_1)$ and use
$\log(L)_r=r\log L+O(1)$ and
$\log P_k=\tfrac12 k\log k-O(k)$ to conclude.
\end{proof}

This example concerns the score of a prescribed law. It
does not give a gap between dependence and independent
sampling, since both sides here use the same independent
experiment.

\section{Signed sums and a deterministic estimate}\label{sec:signed}

\subsection{The cost of cancellation}
For a random vector $X$ write $X^+=X_+$ and $X^-=(-X)_+$.

\begin{lemma}\label{lem:cancel}
Let $X_1,\ldots,X_m$ be independent integer vectors of the
same dimension, with finite support. Put
$P=\sum_i X_i^+$, $D=\sum_i X_i^-$ and let
$C=\min(P,D)$ coordinatewise. Then
\begin{equation}\label{eq:cancel}
 \Ent(C)\le(\log\ee)\sum_i\E\|X_i\|_1 ,
\end{equation}
where $\ee$ denotes the base of natural logarithms.
\end{lemma}
\begin{proof}
At a coordinate $j$, write $a=\E P_j$ and $b=\E D_j$.
Since the two signs cannot occur together in one summand,
independence gives $\E C_j\le\E(P_jD_j)\le ab$.
A nonnegative integer variable of mean $u$ has entropy at most
\[
        \log(1+u)+u\log(1+1/u)\le2(\log\ee)\sqrt u .
\]
Compare with the geometric distribution of that mean and use
$\ln(1+v)\le\sqrt v$, with the limiting convention at zero.
Now $2\sqrt{ab}\le a+b$. Sum over $j$ and use subadditivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:independent}]
Encode $a\in A$ as a sorted word of length $k$, using
$|a_j|$ copies of the signed symbol $(j,\operatorname{sgn}a_j)$
and padding with a dummy symbol. For $F(z)=z_+$ retain only
the positive symbols before padding. Use one fixed order.
Write $Y$ for the separate column multisets and $T$ for the
output $F(\sum_i X_i)$. For arbitrary draws,
\begin{equation}\label{eq:erase}
                      \Ent(T)\le \Ent(Y)+mk .
\end{equation}
For the signed word $Y$ determines $T$. For the positive
word $Y$ determines the positive totals $P$. There are at most
$\prod_j(1+P_j)\le2^{mk}$ possible outputs below $P$.

For independent draws use primes on $T,Y,C$. In either encoding
$T'$ together with $C'$ determines the multiset of all recorded
symbols, including the number of dummies. Assigning a column
to every occurrence recovers $Y'$, giving
\[
     \Ent(Y')\le\Ent(T')+(\log\ee)mk+mk\log k
\]
by Lemma~\ref{lem:cancel}. The average row law in the two
experiments is identical after encoding. Apply
\eqref{eq:upper} and \eqref{eq:lower} and use
$\log \Bell(k)\le k\log k$. The resulting difference is at most
$6mk\log(2k)$. To obtain \eqref{eq:sparse}, take a uniform
output and one fixed representation of each output.

For the lower example take the complete $k$-partite
$k$-uniform hypergraph with $m$ vertices in each class.
The number of degree records is $\binom{2m-1}{m}^k$, with
logarithm $2mk-O(k\log(2m))$. Under any independent draws
the degree $Z$ of one vertex is a sum of independent
indicators. Its probabilities $p_j$ obey $p_1^2\ge2p_0p_2$,
by expanding the square of the sum of the odds and using
continuity for deterministic indicators. The geometric law
$Q(j)=2^{-1-j}$ violates this inequality strictly.
Merging all values above two into a single atom and using
compactness gives $\KL(\operatorname{Law}(Z)\Vert Q)\ge c_0>0$
uniformly. Therefore $\Ent(Z)\le1+\E Z-c_0$.
Summing over the $mk$ vertices gives at most $(2-c_0)mk$
bits, proving the claimed gap.
\end{proof}

When $m<k$ a direct count improves the dependence in
\eqref{eq:independent} to $O(mk\log(2m))$. Let $\nu$ denote
the average law of the encoded rows. For arbitrary dependence
the output entropy is at most $m\Ent(\nu)+mk$, by concavity
and \eqref{eq:erase}. For independent rows the entropy of
their ordered encodings is at least $m\Ent(\nu)-m\log m$, since conditioning a uniform random row on its index costs at most
$\log m$ bits. Given the output and the cancellation vector,
assign each of at most $mk$ recorded nondummy occurrences
to a row. This recovers the ordered encodings, since they are
sorted within each row. Lemma~\ref{lem:cancel} proves the bound.

\subsection{An algorithm for explicit sets}
The proof of \eqref{eq:sparse} suggests an optimization over
sampling laws. A deterministic sequence of rows suffices to
obtain both a lower and an upper estimate. We give the
algorithm for column records first.

\begin{theorem}\label{thm:greedy}
Given $E$ of size $N$ and $m\ge1$, a deterministic algorithm
returns a rational number $Q\ge1$ satisfying
\begin{equation}\label{eq:greedy}
       |\log N_m(E)-m\log Q|\le 6mk\log(2k).
\end{equation}
For fixed $k$ and column labels in $[kN]$, it uses
$O_k(N\log^2(2N))$ operations on words of $O_k(\log(2N))$
bits after comparing $m$ with $N$. The same conclusion
with an absolute constant in place of six holds for
$\log|F(mA)|$ in Theorem~\ref{thm:independent} with $N=|A|$.
\end{theorem}
\begin{proof}
If $m\ge N$, return one, using the bound
$\binom{N+m-1}{m}\le2^{2m}$ on the number of row multisets.
Otherwise initialize a counter $c_{J,v}=1$ at every
nonempty projection value that occurs. At each of $N$ steps
choose a row $e_i$ whose score
\[
           s_m(e_i;c/N)
            =\min_{\pi\vdash[k]}\sum_{J\in\pi}
                    \log_+\frac{N}{m c_{J,(e_i)_J}}
\]
is within one bit of the current maximum, and increment every
counter for that row by one. Here $c/N$ is a table as in
\eqref{eq:code}. At the end set $\log Q$ equal to the
largest final score. Each final projection table has mass
at most two, so \eqref{eq:code} applied to uniform records
gives
\[
                \log N_m(E)\le m(\log Q+k\log(2k)+4).
\]
For $k=1$ this is also within the stated bound.

For the lower estimate let $\mu$ be the empirical law of the
$N$ choices. Every score at selection was at least $\log Q-1$,
by monotonicity of the counters. For row $e_i$ take a
minimizing partition for its final score $s_m(e_i;\mu)$.
Group the losses from the selection score to this score by
the blocks of these partitions. A block value $(J,v)$
occurs in $n=N\mu_J(v)$ selected rows and is used by the
chosen partitions on $r\le n$ of them. At its $j$th use the
counter before the increment was at least $j$. Its total
contribution to the loss is at most
\[
       \sum_{j=1}^r\log(n/j)
        \le r\log(n/r)+r\log\ee
        \le |J|r\log k+\frac{n k^{-|J|}}{\ee\ln2}
                                      +r\log\ee ,
\]
with the zero convention for $r=0$. The last inequality
maximizes $z\log(c/z)$ over $z>0$. Summing, we have
$\sum |J|r=kN$, $\sum r\le kN$, and
$\sum n k^{-|J|}=N((1+1/k)^k-1)$. Hence
\[
            W_m(\mu)\ge\log Q-2-k\log k-k\log\ee .
\]
Use \eqref{eq:lower} for independent draws of law $\mu$.
The estimates also apply to the signed and positive-part
problems using the respective encodings, \eqref{eq:erase}
and Lemma~\ref{lem:cancel}. Duplicate encoded words may be
identified, retaining one preimage for the lower bound.

For the implementation, sort the projected keys once to
associate each row with its counters. Use a maximum heap
of last computed scores, which are upper bounds on the
current ones. Recompute the largest key. If it falls by
more than one bit, update it and retry. Otherwise take
this row and keep the recomputed upper bound in the heap.
Every retry loses more than one bit on a key initially
at most $\log N$ by the one-block partition. There are
$O(N\log(2N))$ heap operations and a final scan.
All comparisons are exact using the rational powers of
two of the scores, obtained by multiplying the positive
factors $\max(1,N/(mc_{J,v}))$ and minimizing over
partitions. For fixed $k$ these numbers have the asserted
bit length.
\end{proof}

\section{Ratios in integer tensor networks}\label{sec:model}

\subsection{The counting problem}
Let $G=(V,E)$ be a finite connected simple graph with $n$ vertices.
Each edge $e$ carries a label in $[d_e]=\{1,\ldots,d_e\}$, where
$d_e\ge2$. Call an edge \emph{binary} if $d_e=2$. At height $s$ a
vertex $v$ has an integer array $T_v$ of maximum absolute entry at
most $s$. The array takes a bit $x_v$ and the labels on the edges
incident to $v$. We require
\begin{equation}\label{eq:pair}
 \sum_{i\in\prod_{e\in E}[d_e]}
     \prod_{v\in V} T_v(x_v,i_{\partial v})
     = A\,\mathbf 1_{\{x=0^V\}}+B\,\mathbf 1_{\{x=1^V\}},
       \qquad AB\ne0 .
\end{equation}
The set of possible absolute ratios $|A/B|$ is denoted by
$\Rat_G(s)$. Write $\num(r)$ for the positive numerator of a
positive rational number in lowest terms. Thus
$\num(|A/B|)=|A|/\gcd(|A|,|B|)$.

Join $t$ disjoint copies of $G$ by $t-1$ new binary edges in
any tree pattern, with arbitrary attachment vertices. Write
$G^{(t)}$ for the resulting graph. Fix an integer base $b\ge2$,
take $S=b^h$ with $h\in\Z_{\ge0}$, and define
\begin{equation}\label{eq:count}
 \M_t(S)=\{P\in\Z_{>0}:\ PS^{nt}=\num(r)
                 \text{ for some }r\in\Rat_{G^{(t)}}(S)\},
 \qquad H_t(S)=\log|\M_t(S)|.
\end{equation}
We call $P$ a multiplier. Divisibility by $S^{nt}$ is imposed
\emph{after} cancellation on the whole network. It need not hold on
any individual copy. The set in \eqref{eq:count} is independent
of the joining pattern by Theorem~\ref{thm:bridge} below.

Delete the binary bridges of $G$ and call the resulting components
its \emph{pieces}. Write $\U=\U(G)$, $n_U=|V(U)|$,
$N_U=\prod_{e\in E(U)}d_e$, $N=\prod_U N_U$, and
$n_*=\max_U n_U$. An empty product is one. The largest multiplier
is $N^t$ at every height. The asymptotic capacity in bits per
copy is
\begin{equation}\label{eq:R}
 R=\sum_{U\in\U} R_U,\qquad
 R_U=\begin{cases}
 \lfloor\log_p N_U\rfloor\log p & \text{if } b
                       \text{ is a power of a prime }p,\\
 \log N_U &\text{if } b \text{ has at least two prime divisors}.
 \end{cases}
\end{equation}
We will prove that $H_t(S)/t\to R$ if $\log S/\log t\to\infty$.
At any fixed height the limit is zero.

\subsection{A criterion from one copy}
For every positive integer $s$, including those that are not
powers of $b$, put
\begin{equation}\label{eq:support}
 \Pset_G(s)=\{q\text{ prime}:\ q\mid\num(r)
                         \text{ for some }r\in\Rat_G(s)\},
 \qquad D_G(s)=|\Pset_G(s)|.
\end{equation}
There is no divisibility requirement by $s^n$ here. A prime
in $A$ contributes only if $\nu_q(A)>\nu_q(B)$.

Two edges illustrate why the order of these operations matters.
At height two, on a binary edge use the two rows $(2,1),(1,-2)$
at both ends. The constant entries are $(5,5)$. The prime five
cancels and in fact cannot occur in any reduced numerator here,
by \eqref{eq:max} and \eqref{eq:Dbounds} applied to the two
singletons. On a ternary edge at the same height the pair
$(5,1)$ is possible. Use the zero rows $(1,1,1),(2,2,1)$
and the one rows $(1,-1,0),(1,0,-1)$. The prime five is now
present, although it exceeds the largest one-copy multiplier,
three. Replacing the zero rows by $(2,2,2),(2,2,0)$ gives
$(8,1)$. Joining one copy of the first ternary realization and
two of the second gives multiplier $5\cdot8^2/2^6=5$.

\begin{theorem}[Growth criterion]\label{thm:criterion}
Suppose $R>0$. Uniformly for $S\ge2$ a power of $b$ and
$t\ge2$, write $D=D_G(S)$ and $L=1+\log S$. Then
\begin{equation}\label{eq:order}
 H_t(S)\asymp_{G,b}
 D\log\left(1+\frac{t}{DL}\right)
 +\frac{t}{L}\log\left(1+\frac{DL}{t}\right).
\end{equation}
For any schedule $S=S(t)\to\infty$,
\begin{align}
 H_t(S)/t\longrightarrow0
    &\ \Longleftrightarrow\
       \limsup_{t\to\infty}\frac{\log D_G(S)}{\log t}\le1,
       \label{eq:zerorate}\\
 \liminf_{t\to\infty} H_t(S)/t>0
    &\ \Longleftrightarrow\
       \liminf_{t\to\infty}\frac{\log D_G(S)}{\log t}>1.
       \label{eq:posrate}
\end{align}
Moreover $H_t(S)=\Theta(t/\log t)$ if and only if
$D_G(S)=\Theta(t/\log t)$. The equivalence also holds with
both occurrences of $\Theta$ replaced by $o$, or both by
$\omega$.
\end{theorem}

The implied constants throughout may depend on $G$, including
its edge sizes, and on $b$. We isolate the graph invariants
\begin{equation}\label{eq:rho}
 \rho_-=\liminf_{s\to\infty}\frac{\log D_G(s)}{\log s},
 \qquad
 \rho_+=\limsup_{s\to\infty}\frac{\log D_G(s)}{\log s}.
\end{equation}
They lie in $[1,n_*]$. On $S=t^{\beta+o(1)}$ with
$0<\beta<\infty$ and $R>0$, the upper limiting rate is positive
exactly for $\beta>1/\rho_+$, and the lower limiting rate is
positive exactly for $\beta>1/\rho_-$. In particular the
corresponding rates vanish at equality. The question whether
$\rho_-=\rho_+$ for every graph remains open here.

The pieces that supply a budget and the pieces that supply
large primes need not coincide. For instance, both graphs
in the first two rows of Table~\ref{tab:join} have zero rate
on their own, but the joined graph has positive rate. We prove these values in Example~\ref{ex:join}.

\begin{table}[ht]
\centering
\caption{Rates in base $257$ at $S=t^{1/3+o(1)}$. The path has
six vertices and three labels on each edge. The other graph
has two vertices and one edge with $257$ labels. The last row
joins the two graphs by a binary bridge.}
\label{tab:join}
\smallskip
\begin{tabular}{@{}lccc@{}}
\toprule
Graph & $R$ & $\rho_-=\rho_+$ & $\lim H_t(S)/t$\\
\midrule
Path & $0$ & $6$ & $0$\\
Single edge & $\log 257$ & $2$ & $0$\\
Joined graph & $\log 257$ & $6$ & $\tfrac12\log 257$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact gluing}\label{sec:bridge}
\begin{theorem}\label{thm:bridge}
If deleting any collection of binary bridges of $G$ gives
components $K$, then at every positive integer height $s$
\begin{equation}\label{eq:glue}
             \Rat_G(s)=\prod_K\Rat_K(s).
\end{equation}
The product on the right consists of all products of independent
choices. In particular $\Rat_{G^{(t)}}(s)=\Rat_G(s)^t$ as a
set product. For the full decomposition into pieces,
\begin{equation}\label{eq:max}
 \Pset_G(s)=\bigcup_{U\in\U}\Pset_U(s),\qquad
 \max_{r\in\Rat_G(s)}\num(r)=Ns^n,\qquad
 \max \M_t(S)=N^t .
\end{equation}
\end{theorem}

\begin{proof}
It suffices to cut one bridge. On either side of the cut each
physical word gives a two-vector indexed by the open label.
Write $u_0,u_1$ and $v_0,v_1$ for the vectors on the two sides
at their constant words. Their pairing matrix is
$\operatorname{diag}(A,B)$. Both pairs are bases over $\Q$,
so a nonconstant word on either side gives the zero vector.

Write $u_i=a_i u'_i$, $v_i=c_i v'_i$ with primitive integer
vectors and positive contents. Orthogonality forces $v'_1$
and $v'_0$ to be signed quarter-turns of $u'_0$ and $u'_1$,
respectively. Consequently the two same-bit pairings of
primitive vectors have the same absolute value and
$|A/B|=a_0c_0/(a_1c_1)$. To realize this ratio as a product
on the isolated graphs, choose indices $i,j\in\{1,2\}$ with
$u'_0(i)u'_1(j)\ne0$. At the left endpoint fix the label
to $i$ at bit zero and $j$ at bit one. At the right endpoint
use $3-j$ at zero and $3-i$ at one. The two extra coordinate
products have equal nonzero absolute value. The mixed words
stay zero and the local bounds are unchanged. This proves one
inclusion in \eqref{eq:glue}. For the other impose equality
on the cut edge by fixing its label to one plus the bit at
each endpoint.

A positive prime valuation of a product requires a positive
valuation of some factor. Conversely, ratio one is available
on every other component by imposing equality on a spanning
tree and fixing unused labels. This proves the union formula.
A numerator on $U$ is at most $N_U s^{n_U}$ by direct
summation. The numerator of a product divides the product
of the numerators.

To attain the bound, duplicate every edge of size at least
three within $U$. The resulting multigraph has no bridge
and admits a strong orientation by Robbins' theorem
\cite{robbins}. Equivalently, orient the binary edges so
that the piece is strongly connected with the larger edges
available in both directions. This also follows by starting
at a vertex and successively orienting paths through new
vertices with both ends in the old set. Such a path exists
because every remaining component has at least two edges to
the old set. The two ends may coincide.

Use the constant entry $s$ at bit zero at each vertex.
At bit one take the product of the incident functions.
On an oriented binary edge use $(1,-1)$ at its tail and
$(1,0)$ at its head. On an edge of size at least three use
\begin{equation}\label{eq:one}
             u=(1,-1,0),\qquad v=(1,0,-1)
\end{equation}
at the two ends in either order, padding by zeros.
Same-bit one pairings equal one. Every nonempty proper set
of ones has an outgoing edge whose label sum vanishes.
The constant entries are $(N_U s^{n_U},1)$, also for a
singleton. Gluing the pieces and then the copies proves
\eqref{eq:max}. The same equality construction with local
factors $(s,1)$ gives multiplier one.
\end{proof}

For later use let $\pi(y)$ count the primes up to $y$. Ordinary
equality, with one selected site contributing $(q,1)$ and all
others $(1,1)$, shows that
\begin{equation}\label{eq:Dbounds}
            \pi(s)\le D_G(s)\le\pi(Ns^{n_*}).
\end{equation}
We use the prime number theorem \cite[Ch.~6]{mv} $\pi(y)\sim y/\ln y$ in the
sharp estimates of Section~\ref{sec:sharp}. Until then the
Chebyshev bounds $\pi(y)\asymp y/\log y$ for $y\ge2$ suffice.

\subsection{Realizing rational factors}
We need to distribute a prescribed product across pieces.
The following construction allows a small loss from the
maximum even when every binary edge belongs to a cycle.

\begin{lemma}\label{lem:interpolate}
Let $U$ be a piece with $M\ge1$ edges and put $V=N_U$.
If $0<y\le V$ and $Ly\in\Z$ for a power $L$ of $b$, then
$(yS^{n_U},1)$ is attainable on $U$ for all powers $S$ of
$b$ satisfying
\[
       S\ge Z^{2\Delta(U)},\qquad
       Z\ge16M(LV)^4,
\]
where $Z$ is a power of $b$ and $\Delta(U)$ is the maximum
degree in $U$. For a singleton it suffices that $S\ge L$.
\end{lemma}

\begin{proof}
The endpoint $y=V$ follows from Theorem~\ref{thm:bridge}.
Assume $y<V$, put $J=LV$, $\mu=1/(2MJ)$ and choose one
distinguished edge. Set $p_e=y$ on that edge and $p_e=1$
elsewhere. Choose $\lambda_e\in[1/J,1-\mu]$ with product
$y/V$. We can take $1-\mu$ on all but the distinguished
edge since
\[
             1/J\le y/V\le 1-1/J<(1-\mu)^M .
\]
Put $r_e=p_e/(d_e\lambda_e)$. Their product is one and
every subproduct lies in $[1/J,J]$. Indeed its numerator
is at least $1/L$ and its denominator at most $V$, and
the complementary subproduct gives the other inequality.

There are positive incidence factors $\alpha_{w,e}$ with
\begin{equation}\label{eq:allocation}
 \prod_{e\ni w}\alpha_{w,e}=1,\qquad
 \alpha_{w,e}\alpha_{w',e}=r_e\quad(e=ww'),\qquad
 J^{-1}\le\alpha_{w,e}\le J .
\end{equation}
Start them at one and take a spanning tree of the line graph
of $U$. For a tree link between $e$ and $f$ meeting at $w$,
delete the link temporarily. Multiply $\alpha_{w,e}$ by the
product of the $r$'s on the side of $e$ and do the same on the
side of $f$ for $\alpha_{w,f}$. These two multipliers are
reciprocal. At $e$, the products over the complementary
branches together contain every edge except $e$ once.
Any selection of these branches is disjoint, proving all
of \eqref{eq:allocation}.

Orient the binary edges as above and order the other ends
arbitrarily. For one edge of size $d$ write $X=Z^2\alpha_{{\rm tail},e}$,
$Y=Z\alpha_{{\rm head},e}$ and $w=\lfloor Y\rfloor$.
The desired pairing at zero is the integer
$W=Z^3 p_e=\lambda_e dXY$. There exist integers $a,c$ in
$[0,X]$ with
\begin{equation}\label{eq:edge}
                ((d-1)w-1)a+wc=W .
\end{equation}
In fact $Y\ge8/\mu$, $X/Y\ge16MJ^2$. With $z=W/(dw-1)$
we obtain $X/J\le z\le(1-\mu/2)X$ from
$dw-1\ge dY(1-2/Y)$. In particular $dw\le z$ and
$z+w\le X$. Choose $a\equiv-W\pmod w$ in $[z,z+w)$.
Then $c=z-((d-1)w-1)(a-z)/w$ is an integer in $[0,z]$.

Use the following incidence vectors, truncating the second
row at $d$ entries and padding $u,v$ of \eqref{eq:one} by zeros.
\[
\begin{array}{c|cc|cc}
 &\text{tail at }0&\text{head at }0&\text{tail at }1&\text{head at }1\\ \hline
 d=2 &(c,a)&(w,w-1)&(w-1,-w)&(-1,-1)\\
 d\ge3 &(a,c,a,a,\ldots)&(w,w,w-1,w,\ldots)&u&v
\end{array}
\]
The constant pairings are $W$ and one. A one at the tail
paired with a zero at the head gives zero, as does the
reverse pairing for $d\ge3$. The bounds at the two ends
are $X,Y$. Multiply the incident entries at each vertex.
If it has $o$ outgoing and $i$ incoming edges, their bounds
multiply to $Z^{2o+i}$ by \eqref{eq:allocation}. Multiply
the zero row there by the integer $S/Z^{2o+i}$. Each edge
has contributed a factor $Z^3$ at zero, which these rescalings
cancel. Strong connectivity eliminates every mixed word.
\end{proof}

\begin{corollary}\label{cor:spectrum}
For fixed $t$ the sets $\M_t(b^h)$ stabilize as $h$ grows.
The eventual set consists of the positive integers admitting
a factorization
\begin{equation}\label{eq:eventual}
 P=\prod_{a=1}^t\prod_{U\in\U}y_{a,U},\qquad
      y_{a,U}\in\Z[1/b],\quad 0<y_{a,U}\le N_U.
\end{equation}
This condition is necessary at every height.
\end{corollary}
\begin{proof}
By \eqref{eq:glue}, $PS^{nt}$ divides a product of one
numerator per piece per copy. Distribute the prime powers
of $PS^{nt}$ among these numerators within their multiplicities.
Divide the resulting divisor on each piece by $S^{n_U}$.
This gives \eqref{eq:eventual}. Conversely apply
Lemma~\ref{lem:interpolate} to each factor and impose equality
on the bridges. There are only finitely many integers $P\le N^t$,
so one choice of factors per integer suffices for stabilization.
\end{proof}

\section{The size of the prime support}\label{sec:criterion}

We first dispose of the two regimes in which only polynomially
many multipliers occur. At fixed $S$, associate to each ratio
its signed valuation vector on the finite set of primes in the
numerators, denominators and $S$. By \eqref{eq:glue} the possible
vectors $z$ on $t$ copies are sums of $t$ vectors from this
fixed set. The possible multiplier vectors are exactly
\begin{equation}\label{eq:signed}
        w_q=\max(z_q,0)-tn\nu_q(S)\ge0 .
\end{equation}
There are polynomially many, since every coordinate is $O_S(t)$.
More precisely, the assertion that $(t,w)$ occurs can be written
using nonnegative integer multiplicities summing to $t$ and a
finite disjunction for the signs of the coordinates of $z$.
These are linear equalities and inequalities with existential
quantifiers. By the counting theorem of Woods \cite{woods},
the number of distinct $w$ is eventually a quasipolynomial in $t$.

If $R=0$ and $N=1$, only the multiplier one occurs. Otherwise
$R=0$ requires a prime-power base, say $b=p^\ell$, with
$M=\max_U N_U<p$. Every factor in \eqref{eq:eventual} has
nonpositive $p$-valuation. Their product is integral, so each
valuation is zero and every factor is an integer at most $M$.
The exponents of the $\pi(M)$ available primes are $O(t)$.
Conversely a piece with $N_U=M$ can realize any of these
primes or one as a multiplier at all large heights by
Lemma~\ref{lem:interpolate}. Taking all multisets of at most
$t$ such primes gives, uniformly for $t\ge1$ at these heights,
\begin{equation}\label{eq:zeroR}
                |\M_t(S)|\asymp(1+t)^{\pi(M)} .
\end{equation}

\subsection{Paying for a prime}
Assume $R>0$ for the rest of this section. We will use two facts
about powers of the base. First, for $1<S\le S'$ both powers
of $b$, one has $\M_t(S)\subseteq\M_t(S')$. The reduced
denominator at $S$ is coprime to $b$ by \eqref{eq:count}.
Multiplying each zero slice by $S'/S$ therefore preserves the
multiplier. Second, for some fixed $m$, a group of $m$ copies
can supply the pair
\begin{equation}\label{eq:group}
                        (bS^{nm},1)
\end{equation}
at all sufficiently large heights. For $b=p^\ell$ choose $m$
with $m\sum_U\lfloor\log_p N_U\rfloor\ge\ell$, and distribute
the $\ell$ factors of $p$ across the pieces. For two distinct
primes $p,q$ of $b$, the positive numbers $p^i q^j$, $i,j\in\Z$,
are dense in the positive reals. Indeed the additive group
generated by $\log p,\log q$ contains arbitrarily small positive
numbers by the pigeonhole principle and unique factorization.
Choose $m$ with $N^m>b$. On all pieces but one choose such
numbers sufficiently close to their upper bounds $N_U$ from
below. The quotient making the product $b$ then fits on the last
piece. In both cases apply Lemma~\ref{lem:interpolate}.
By \eqref{eq:glue} the copies in a group need not be adjacent.

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
Recall $\mathcal F$ from \eqref{eq:highlight}.
For positive integers $d,k$, the logarithm of
$\binom{d+k}{k}$ lies between $\mathcal F(d,k)/2$ and $\mathcal F(d,k)$.
The product formula for the binomial coefficient gives each
of the two lower terms separately. The upper bound follows
by the binomial theorem with probabilities $d/(d+k),k/(d+k)$.
The function $\mathcal F$ is increasing in both variables and homogeneous
of degree one, so multiplying either argument by a bounded
positive factor bounded away from zero preserves its order.

Suppose first that $S$ is large and $S\le t^2$.
Every prime in a multiplier belongs to $\Pset_G(S)$ by
Theorem~\ref{thm:bridge}. Those above $S^{1/8}$ have total
multiplicity $O(t/L)$ since $P\le N^t$. Their exponents
can be specified in $O(\mathcal F(D,t/L))$ bits. The smaller primes
cost $O(S^{1/8}\log(2t))$ bits even if recorded separately.
This error is absorbed by the same bound. Indeed
$D\ge S^{1/4}$ by \eqref{eq:Dbounds} for large $S$, and
\[
 \mathcal F(D,t/L)\ge S^{1/4}\log(1+t/(LS^{1/4}))
                         \gg S^{1/4}\log t
\]
since $S^{1/4}\le\sqrt t$ and $L\ll\log t$.

For a matching lower estimate, discard primes at most $S^{1/8}$
and the prime divisors of $b$. By \eqref{eq:Dbounds} at least
a fixed positive fraction of the $D$ primes remain. For each
such $q_i$ choose a witness $(A_i,B_i)$ in \eqref{eq:support}.
Draw an arc $i\to j$ when $i\ne j$ and $q_j\mid A_iB_i$.
Every outdegree is bounded since $|A_iB_i|\le C_G S^{2n}$.
Every induced subgraph thus has bounded average undirected
degree. Repeatedly keep a vertex of minimum degree and remove
it and its neighbors. This leaves $\gg D$ indices with no
arcs between them. In a product of their ratios the valuation
at each selected prime is its own positive valuation difference
times the multiplicity of its witness.

At a prime $p\mid b$, each witness falls short of the required
baseline $n\nu_p(S)$ by at most
$n\nu_p(S)+\log_p(C_G S^n)=O(L)$. Use $O(L)$ groups
\eqref{eq:group} per witness to cover all shortfalls. Unused
copies supply $(S^n,1)$. These operations involve no selected
prime. Thus all multisets of at most $\lfloor ct/L\rfloor$
selected witnesses, for a sufficiently small fixed $c>0$,
give distinct multipliers. Their logarithmic count is
$\gg \mathcal F(D,t/L)$.

If $S>t^2$, \eqref{eq:Dbounds} gives $\mathcal F(D,t/L)\asymp t$.
Use $P\le N^t$ for the upper bound. The largest power of $b$
at most $t^2$ is comparable to $t^2$, so the previous case
and monotonicity give the lower bound for all large $t$.
For each bounded height $S\ge2$ the two sides of
\eqref{eq:order} have order $\log(2t)$, since the products
$N^i$, $0\le i\le t$, all occur. Bounded $t$ is covered
by $1,N^t\in\M_t(S)$ and the same estimates for $\mathcal F$.

It remains to read the transitions from \eqref{eq:order}.
As $S\to\infty$, $L\asymp\log D$ by \eqref{eq:Dbounds}.
When $t^{1/2}\le D\le t^2$, divide the estimate by $t/L$
to obtain, up to constant factors,
\[
     u\log(1+1/u)+\log(1+u),\qquad u=DL/t .
\]
This function tends to zero at zero, is bounded above and
below by positive constants on compact subintervals of
$(0,\infty)$, and has order $\log u$ at infinity.
For $D<t^{1/2}$ we have $H_t(S)=O(t^{1/2}\log t)$,
and for $D>t^2$ we have $H_t(S)\asymp t$.
These comparisons give the three claims at scale $t/\log t$.
On any subsequence on which $\log D/\log t$ has a limit,
the rate tends to zero if that limit is at most one,
and is bounded below by a positive constant if it exceeds one.
This proves \eqref{eq:zerorate} and \eqref{eq:posrate}.
\end{proof}

\begin{corollary}\label{cor:powers}
If $S=t^{\beta+o(1)}$ with $0<\beta<\infty$, then
\[
 \liminf_{t\to\infty}\frac{\log D_G(S)}{\log t}=\beta\rho_-,
 \qquad
 \limsup_{t\to\infty}\frac{\log D_G(S)}{\log t}=\beta\rho_+ .
\]
In particular the two thresholds in Section~\ref{sec:model}
hold without a monotonicity assumption on the schedule.
\end{corollary}
\begin{proof}
For every fixed $\gamma>0$ the consecutive sampled heights
$\lfloor t^\gamma\rfloor$ have ratio tending to one.
Monotonicity of $D_G$ sandwiches every skipped integer height
between consecutive samples, preserving both logarithmic
exponents in \eqref{eq:rho}. Bound $S$ between the samples
at $\gamma=\beta-\eps$ and $\gamma=\beta+\eps$ and let
$\eps$ decrease to zero.
\end{proof}

\section{A variational formula for the rate}\label{sec:rate}

Let $\B$ be the set of primes dividing the height base $b$.
Use $K$ for either $G$ or one piece $U$. Write $n_K=|V(K)|$,
and use $R_K,N_K$ from \eqref{eq:R} and Section~\ref{sec:model},
with $R_G=R$ and $N_G=N$. For a ratio $r\in\Rat_K(S)$ define
its vector of base valuations and its cost by
\begin{equation}\label{eq:cost}
   \eta(r)=(\nu_p(r))_{p\in\B},\qquad
   C_K(\eta)=R_K+n_K\log S-\sum_{p\in\B}\eta_p\log p .
\end{equation}
The entries of $\eta$ are signed. A ratio with a base prime in
its denominator has an increased cost.

\begin{lemma}[Cost bounds]\label{lem:cost}
All costs in \eqref{eq:cost} are nonnegative. For the product
$W(r)$ of prime powers outside $\B$ in $\num(r)$,
\begin{equation}\label{eq:weight}
 \log W(r)\le C_K(\eta)+\log N_K-R_K,\qquad
 C_K(\eta)\le 2n_K\log S+R_K+\log N_K .
\end{equation}
In any realization of a multiplier with $S>1$, use either
one ratio per copy or one ratio per piece per copy. In both
descriptions the sum of costs is at most $Rt$.
\end{lemma}
\begin{proof}
Both reduced coordinates are at most $N_K S^{n_K}$ by
Theorem~\ref{thm:bridge} and interchange of the bits.
The first inequality follows by subtracting the positive
base valuations from the logarithm of the numerator, and
the second by bounding the denominator. If $R_K=\log N_K$
this proves nonnegativity. For $b$ a power of $p$, the
valuation on each piece is at most
$n_U\nu_p(S)+\lfloor\log_p N_U\rfloor$. Add over the pieces
by \eqref{eq:glue}. Finally, for every $p\mid b$ the total
signed valuation is at least $nt\nu_p(S)>0$ by
\eqref{eq:signed}. Summing \eqref{eq:cost} proves the assertion.
\end{proof}

\subsection{The finite optimization}
Let $\mathcal K$ stand for either $\{G\}$ or $\U$. Fix a cutoff
$z>\max\B$. A ratio $r\in\Rat_K(S)$ is \emph{active} if
$\num(r)$ has a prime factor above $z$. Its word lists all
such factors in nondecreasing order with multiplicities, padded
with the symbol $1$ to length
\[
       k_K=\max\left(1,\left\lfloor
                       \frac{\log(N_K S^{n_K})}{\log z}
                                    \right\rfloor\right).
\]
A law on active ratios induces a law on these words. We use
$W_u$ of \eqref{eq:score} for this induced law, with real
$u>0$ allowed.

Choose real multiplicities $a_{K,r}\ge0$ subject to
\begin{equation}\label{eq:budget}
 \sum_{r\in\Rat_K(S)}a_{K,r}=t\quad(K\in\mathcal K),\qquad
 \sum_{K,r}a_{K,r}\nu_p(r)\ge nt\nu_p(S)\quad(p\in\B).
\end{equation}
For each $K$ let $m_K$ be the sum of the active multiplicities
and $\mu_K$ their normalization to a probability law when
$m_K>0$. Define
\begin{equation}\label{eq:budgetvalue}
 \mathcal V_{\mathcal K}(t,S;z)=
        \max_{a\ {\rm satisfying}\ \eqref{eq:budget}}
             \sum_{K\in\mathcal K}m_K W_{m_K}(\mu_K).
\end{equation}
A term with $m_K=0$ is zero. This is a continuous optimization
on a compact polytope. For continuity at zero, the one-block
partition bounds a term by $m_K(\log|\Rat_K(S)|+
\log_+(1/m_K))$. The baseline ratios $S^{n_K}$ give a
feasible choice. The cost bound in Lemma~\ref{lem:cost} holds
for real multiplicities satisfying \eqref{eq:budget} as well.

\begin{theorem}[Rate with separate valuation constraints]\label{thm:rate}
For fixed $B>0$ and $0<\delta\le1$, uniformly for powers
$S\le t^B$ of $b$ and $t^\delta\le z\le t$,
\begin{equation}\label{eq:rate}
       H_t(S)=\mathcal V_{\mathcal K}(t,S;z)
                                 +O_{G,b,B,\delta}(t/\log t)
\end{equation}
for either choice of $\mathcal K$. For cutoff $t$ the order
of the error cannot in general be improved.
\end{theorem}

\begin{proof}
The number of prime factors above $z$ in either reduced
coordinate, counted with multiplicity, is bounded by a constant.
Every active ratio costs at least $\log z-O_G(1)$ by
\eqref{eq:weight}. Hence
\begin{equation}\label{eq:active}
                  \sum_K m_K=O(t/\log t).
\end{equation}
If $R=0$ there are no active ratios in a feasible solution,
and the claim follows from \eqref{eq:zeroR} and the fixed-height
estimate. When no active ratio exists at all, the primes at
most $z$ suffice for the upper bound below. This includes $S=1$
for large $t$.

\smallskip\noindent
\emph{Upper bound.}
Draw a uniform multiplier and fix a representation of it by
ratios, using \eqref{eq:glue}. For $S>1$ the expected numbers
of uses give a feasible point of \eqref{eq:budget}. The upper
bound \eqref{eq:upper} applies to the active column records
even though the number of rows is random. Indeed in the proof
of \eqref{eq:code} take $m=m_K$ and $p_J$ the projected law
of $\mu_K$. The expected block cost uses only the expected
counts of the rows. The geometric code works without knowing
the number of rows. By \eqref{eq:active}, the joint entropy
of all these records is at most
$\mathcal V_{\mathcal K}(t,S;z)+O(t/\log t)$.

The records determine the product of all positive powers of
primes above $z$. Its total multiplicity is $O(t/\log t)$ in
every representation, by the same cost bound. Recording the
divisor that survives cancellation costs $O(t/\log t)$ bits.
Primes at most $z\le t$ cost another $O(t/\log t)$ bits.
Indeed those up to $\sqrt t$ require $O(\sqrt t\log t)$
bits separately. There are $O(t/\log t)$ remaining primes
and their total multiplicity is $O(t/\log t)$ since
$P\le N^t$. Counting their multisets proves the upper bound.

\smallskip\noindent
\emph{Independent rounding.}
Take a maximizer in \eqref{eq:budgetvalue} with a positive
value. Then $NS^n>z$, so $\log S\asymp\log t$. In each $K$
we may suppose that at most $|\B|+1$ inactive ratios have
positive multiplicity. Indeed their average valuation vector
is a convex combination of that many vectors by
Carath\'eodory's theorem. This change preserves the constraints
and objective.

Set $\gamma=t^{-1/4}$. Use
$l_K=\lfloor(1-\gamma)m_K\rfloor$ independent draws from
$\mu_K$, independently also across $K$. For each retained
inactive ratio use $\lfloor(1-\gamma)a_{K,r}\rfloor$ copies.
At least $\gamma t$ positions remain free in every $K$.
Reserve $\lfloor\gamma t/j\rfloor$ groups of $j$ whole copies
for \eqref{eq:group}, where $j$ is the fixed group size
there. Fill the rest with baseline ratios. Pairing the positions
across pieces is immaterial by \eqref{eq:glue}.

Measure each valuation relative to the baseline $n_K\nu_p(S)$.
Before the groups are added, every expected excess is at least
$-O(\log t)$ since only a bounded number of multiplicities
were rounded down and each valuation is $O(\log t)$ in absolute
value. The groups add $\gg t^{3/4}$ at every $p\in\B$.
By independence and \eqref{eq:active} each variance is
$O(t\log t)$. Chebyshev's inequality shows that the probability
of failing any constraint is $O(t^{-1/2}\log t)$.

\smallskip\noindent
\emph{Entropy after cancellation.}
Let $Y$ be the collection of the active column records.
By independence, \eqref{eq:lower} and monotonicity of the
scores in the sample size,
\begin{equation}\label{eq:roundentropy}
     \Ent(Y)\ge\sum_K l_K W_{m_K}(\mu_K)-O(t/\log t)
         \ge \mathcal V_{\mathcal K}(t,S;z)-O(t/\log t).
\end{equation}
A group with $m_K<1$ costs $O(\log t)$ by the one-block
bound, since $|\Rat_K(S)|\le(N_K S^{n_K})^2$. For $m_K\ge1$
the score average is $O(\log t)$, so the discarded fraction
and rounding cost $O(t^{3/4}+\log t)$ bits.

Let $T$ be the positive part of the total signed valuations
above $z$, even on a failed sample. The deterministic inactive
ratios have denominator primes above $z$ in only a bounded
number of positions in this valuation vector. The groups
from \eqref{eq:group} and the baseline use no such primes.
Record the positive totals of the active draws at these
exceptional primes in $O(\log t)$ bits. Everywhere else
the vector $T$ and the cancellation vector of the independent
active draws recover the positive totals. The latter
cancellation vector has entropy $O(t/\log t)$ by
Lemma~\ref{lem:cancel}, since every draw has bounded
$\ell_1$-norm in these coordinates. To recover $Y$ it remains
to assign each positive occurrence to a piece and a column,
with a bounded number of choices per occurrence. The dummy
counts then follow. Thus $\Ent(T)\ge\Ent(Y)-O(t/\log t)$.

On success, $T$ is determined by an attainable multiplier.
On failure it takes at most $2^{O(t\log t)}$ possible values
by the bound on the product of all numerators. Conditioning
on the failure indicator gives
$\Ent(T)\le1+H_t(S)+O(\sqrt t\log^2t)$.
Together with \eqref{eq:roundentropy} this proves \eqref{eq:rate}.

Finally take a single ternary edge in base two, $t=3S^2$
and $z=t$. No numerator exceeds $t$, so the optimization
is zero. The construction in Theorem~\ref{thm:sharp} below
gives $H_t(S)\asymp t/\log t$, proving sharpness for this cutoff.
\end{proof}

\begin{example}[A valuation budget with cancellations]\label{ex:39}
Take one ternary edge, $b=6$, $S=216$, $t=z=39$.
Restrict the ratios to
\[
             2S^2,\quad 3S^2,\quad q_i/q_{i+1}
                                    \quad(i\in\Z/11\Z),
\]
where the $q_i$ are the first eleven primes greater than $39$.
For the first two ratios use the zero rows $(S,S,S)$ paired
with $(S,S,0)$ or $(S,S,S)$, and the one rows in
\eqref{eq:one}. For the last ratios use $q_i e_1,q_{i+1}e_2$
at one endpoint for the two bits and $e_1,e_2$ at the other.

Each active row incurs a deficit of six at both $2$ and $3$.
Each other row pays one unit at one of the primes. Hence the
total active mass is at most three, attained with eighteen
rows of each inactive type. On this restricted list the
objective in \eqref{eq:budgetvalue} equals
$\sum_i a_i\log_+(1/a_i)$ for the active masses $a_i$.
It is maximized at $a_i=3/11$. Indeed the terms with
$a_i<1$ have total mass $r\le3$, so their sum is at most
$r\log(11/r)$, increasing up to $3$.

With exactly three active rows, $286=\binom{13}{3}$ input
multisets give $253$ distinct multipliers. To verify the
count write $c_i$ for the multiplicity of row $i$. The
exponent at $q_i$ is $(c_i-c_{i-1})_+$. For a triple
repetition there are $11$ cubes. A doubled row and a
singleton give $11$ squares, $11$ products of adjacent
primes and $88$ products $q_i^2q_j$ with nonadjacent indices.
Three distinct rows in one run give $11$ single primes.
In two runs they give all $44$ nonadjacent pairs of run
starts, since one may extend the start followed by the longer
cyclic gap.
Three runs give $11\binom{7}{2}/3=77$ triples, by placing
at least one empty position in every gap. These disjoint
cases count only the displayed subfamily of the full spectrum.
\end{example}

\begin{proposition}[Computation from an explicit input]\label{prop:lp}
In the polynomial range of Theorem~\ref{thm:rate}, given
the lists of ratios with their prime factorizations, one
can estimate $H_t(S)$ within $O(t/\log t)$ in deterministic
time polynomial in the list length and $\log t$ for fixed
$G,b,B,\delta$. The cutoff may be taken to be $t$.
\end{proposition}
\begin{proof}
Let $N'$ be the total list length and $L=N'\lceil\log(2t)\rceil$.
Use separate counters for the projection values on each $K$,
initialized at one. In each of $L$ rounds assign an active ratio
with word $e$ the price
\[
          \min_{\pi\vdash[k_K]}\sum_{J\in\pi}
                         \log_+\frac{L}{t c_{J,e_J}} .
\]
Give inactive ratios price zero. Maximize the total price
weighted by $a$ subject to \eqref{eq:budget}, rounding unit
prices down to integers. The rounding error is $O(t/\log t)$
by \eqref{eq:active}. This linear program has a fixed number
of constraints apart from nonnegativity, so enumeration of
basic solutions suffices. Unit prices can be rounded exactly
by comparing rational products with powers of two. Add
$a_{K,r}/t$ to every counter for each active ratio $r$.
A counter increases by at most one in a round.

Let $V$ be the maximum total price at the final counters,
without rounding. It is enough to compute it with rounding.
In the block description \eqref{eq:code} use geometric
parameters
\[
 (2k_K)^{-|J|}\min(1,tc_{J,v}/L).
\]
For each $J$ the sum of $tc_{J,v}/L$ over $v$ is
$O(t/\log t)$ by \eqref{eq:active} and the initialization.
Thus the upper bound proof of Theorem~\ref{thm:rate} gives
$H_t(S)\le V+O(t/\log t)$.

For the other inequality average the $L$ chosen solutions
to obtain a feasible $\bar a$. The exact price in each round
was at least $V-O(t/\log t)$ by monotonicity. To compare it
with the objective at $\bar a$, use for each row the partition
minimizing its charge at $\bar a$. Fix a cell with cumulative
increment $n$ and let $u_i$ be the part of its increment in
round $i$ charged by these partitions. Its counter before
round $i$ is at least $\sum_{j\le i}u_j$. Its total loss
in units of increments is therefore at most
\[
      \sum_{i:u_i>0}u_i\log\frac{n}{\sum_{j\le i}u_j}
                     \le \int_0^n\log(n/x)\,dx=n\log\ee .
\]
Indeed the projection mass in the objective at $\bar a$
is $tn/L$. Summing over cells costs $O(L/\log t)$ by
\eqref{eq:active}, as each row updates a bounded number of
cells. Multiplication by $t/L$ gives the asserted error.
All round solutions can be chosen with polynomial bit
length, and their sums after $L$ rounds still have polynomial
bit length. The proposition makes no efficiency assertion
for producing the input lists.
\end{proof}

\subsection{A sum of budgets and a maximum of efficiencies}
To interpret the limiting rate it is useful to eliminate the
constraints \eqref{eq:budget}. For a probability law $\mu$
on the active ratios of $K$, write
$\bar C_K(\mu)=\E_\mu C_K(\eta(r))$ and put
\begin{equation}\label{eq:lambda}
  \Lambda_K(t,S;z)=\max_\mu\frac{W_t(\mu)}{\bar C_K(\mu)} ,
\end{equation}
with value zero in the absence of active ratios. Denominators
are positive for $z$ large. Deterministic padding columns
leave $W_t$ unchanged.

\begin{corollary}\label{cor:eff}
Under the polynomial range assumptions of Theorem~\ref{thm:rate},
\begin{equation}\label{eq:main}
 \frac{H_t(S)}{t}=R\Lambda_G(t,S;z)+o(1)
              =\left(\sum_{U\in\U}R_U\right)
                           \max_{U\in\U}\Lambda_U(t,S;z)+o(1).
\end{equation}
A piece with $R_U=0$ is included in the maximum.
If $\log S/\log t\to\infty$, the rate tends to $R$.
\end{corollary}
\begin{proof}
The entropy of one column $Q$ under $\mu$ satisfies
$\Ent(Q)\le\E\log Q+O(1)$. Compare its law with weights
proportional to $1/q$ on the dummy symbol and the primes
$z<q\le NS^{n_*}$. The normalizing sum is bounded, by
summing the Chebyshev bound on dyadic intervals from
$t^\delta$ to $Nt^{Bn_*}$. Hence the one-block bound and
subadditivity give
\begin{equation}\label{eq:projectioncost}
 W_t(\mu)\le\sum_j\Ent(Q_j)\le
                   \bar C_K(\mu)+O(1)
\end{equation}
by \eqref{eq:weight}. Thus $\Lambda_K\le1+O(1/\log t)$.
In \eqref{eq:budgetvalue} one can replace $W_{m_K}$ by
$W_t$ at total cost $O(t\log\log t/\log t)$, since
$0\le W_{m_K}-W_t\le k_K\log(t/m_K)$ and
\eqref{eq:active} holds. The upper estimates in
\eqref{eq:main} follow by the total cost bound $Rt$.

For the lower estimate assume $R>0$ and a maximizing law with
positive value. Regard its ratios as full-copy ratios by using
the baseline on other pieces if necessary. This changes their
cost by $R-R_K$ and has no effect on their recorded words
apart from padding. Put $C=\bar C_K(\mu)+R-R_K\asymp\log t$.
For a fixed $0<\xi<R$ use real mass $m=(R-\xi)t/C$ of this
law in the full-copy optimization. With
$a=(n\nu_p(S))_{p\in\B}$ and $\ell=(\log p)_{p\in\B}$, the
remaining mass $t-m$ must supply mean excess at least
\[
      w=\frac{m(a-\E\eta)}{t-m},\qquad
      \|w\|_\infty=O(1),\qquad
      \ell\cdot w=\frac{m(C-R)}{t-m}\le R-\xi ,
\]
where $\eta$ refers to the full copy. If $b$ is a power of
$p$, use the pure multiplier $p^{R/\log p}$, attainable by
Lemma~\ref{lem:interpolate} on each piece. Otherwise choose
a fixed integer $j>(\log b)/\xi$. For
$v_p=\lceil jw_p\rceil$ we have $\ell\cdot v<jR$.
As in the proof of \eqref{eq:group}, choose factors supported
on the base primes just below the capacities of all but one
of the $j|\U|$ pieces. Give the last piece the quotient
making the normalized product $\prod_{p\in\B}p^{v_p}$.
The latter may be rational. There are only finitely many $v$
to consider, so Lemma~\ref{lem:interpolate} works uniformly
for large $S$, which is forced by activity. Giving each of
these $j$ ratios mass $(t-m)/j$ meets the constraints.
The added ratios are inactive. Since $W_m\ge W_t$, we get
the lower bound on letting $\xi$ decrease to zero.

At arbitrary heights the primes up to $t$ still cost
$O(t/\log t)$ bits. The product of positive powers above $t$
has logarithm at most $Rt+O(t/\log t)$ by \eqref{eq:weight}
and the cost bound, since at most $O(t/\log t)$ rows are
active at this cutoff. This gives the upper bound on the rate.
For the lower bound when $\log S/\log t\to\infty$, first use
$S'=b^{\lfloor A\log_b t\rfloor}$ with fixed $A>1$.
Ordinary equality realizes $q(S')^{n-1}$ for all primes
$t<q\le S'$. Their uniform law gives
$\Lambda_G(t,S';t)\ge1-1/A-o(1)$ since the cost is
$R+\log S'$. Use \eqref{eq:main}, monotonicity in height
and then $A\to\infty$.
\end{proof}

\section{Limits on power schedules}\label{sec:profiles}

\begin{theorem}[Interval of rates]\label{thm:limits}
Assume $R>0$. There are continuous functions $f_-,f_+$ on
$(0,\infty)$ such that for each $x>0$ and every schedule
$S(t)=b^{h(t)}=t^{1/x+o(1)}$, the set of subsequential
limits of $H_t(S(t))/(Rt)$ is exactly
\begin{equation}\label{eq:interval}
                           [f_-(x),f_+(x)] .
\end{equation}
The functions depend on $b$ only through the set of its
prime divisors. With signs taken consistently,
\begin{equation}\label{eq:bounds}
 \max\left\{(1-x)_+,\frac{(\rho_\pm-x)_+}{2n_*}\right\}
       \le f_\pm(x)\le (1-x/\rho_\pm)_+ .
\end{equation}
Each function decreases strictly until it reaches zero.
\end{theorem}
\begin{proof}
Fix $0<\eps<1$. For $S$ a large power of $b$ use cutoff
$z=S^\eps$, write $H=\log S$, and put
\[
      F_S(x)=\max_{U,\mu}
          \frac{W_{S^x}(\mu)}{\bar C_U(\mu)},\qquad x\ge\eps ,
\]
over probability laws on active ratios of pieces. For
$\eps\le\log_S t\le B$, \eqref{eq:main} gives
\begin{equation}\label{eq:profile}
              H_t(S)/(Rt)=F_S(\log_S t)+o(1)
\end{equation}
uniformly, since $t^{\eps/B}\le z\le t$. The functions are
nonincreasing and uniformly Lipschitz for fixed $\eps$.
Indeed the numerator has Lipschitz constant at most $k_U H$
and the denominator lies in $[\eps H-O(1),2n_*H+O(1)]$.

Write $d_S=\log D_G(S)/H$. For the random word $Q$ induced by
$\mu$, let $p_j$ be the marginal mass function of column $j$
and put $h_j=-\log p_j(Q_j)$. There are at most $D_G(S)+1$
possible values. With $D'=\log(D_G(S)+1)$ this gives
$\Prob(h_j>D'+u)\le2^{-u}$ for $u\ge0$. Use
\[
      (h_j-xH)_+
        \le (1-xH/D')_+h_j+(h_j-D')_+
\]
and the singleton partition in \eqref{eq:score}. By
\eqref{eq:projectioncost} the sum of the expectations of the
$h_j$ is at most $\bar C_U+O_\eps(1)$. Consequently
\[
               F_S(x)\le (1-x/d_S)_+ + O_\eps(1/H)
\]
on compact intervals. For the lower bound every prime in
$\Pset_G(S)$ above $z$ appears in some column of some piece.
Only $o(D_G(S))$ primes were excluded by \eqref{eq:Dbounds}.
In a column containing $\gg_\eps D_G(S)$ distinct primes choose
one witness per such prime and sample these uniformly.
Every block containing that column pays at least
$(\log D_G(S)-xH-O_\eps(1))_+$. Also the one-site ratios
$q S^{n_U-1}$ for $z<q\le S$ prime give the lower estimate
$(1-x)_+-o(1)$. Thus
\[
        F_S(x)\ge\max\{(d_S-x)_+/(2n_*),(1-x)_+\}-o(1).
\]

For $x>\eps$ put $S_h=b^h$, $t_h=\lfloor S_h^x\rfloor$
and $a_h(x)=H_{t_h}(S_h)/(Rt_h)$. By \eqref{eq:profile} and
the Lipschitz bound, $a_h(x)=F_{S_h}(x)+o(1)$ and the same
holds at any copy count with logarithm to base $S_h$ tending
to $x$. Let $f_-,f_+$ be the lower and upper limits of
$a_h(x)$. They are locally Lipschitz, independent of $\eps$
and satisfy \eqref{eq:bounds}, since the extreme limits of
$d_S$ over powers equal those over integers by monotonicity
of $D_G$.

For strictness fix $\eps<x<y$ along heights with $F_S(y)$
bounded below by a positive constant. In an optimizer at $y$
let $T$ consist of the rows of strictly positive score at $y$,
of total probability $p$. The one-block bound gives
$W_{S^y}(\mu)\le p\log(|\Rat_U(S)|/p)$, so $p$ is bounded
away from zero. On $T$, every partition increases its charge
by at least $(y-x)H$ in passing to $x$. Conditioning on $T$
can then reduce a score by at most $k_U\log(1/p)$, and the
new mean cost is at most $\bar C_U/p$. It follows that
\[
 F_S(x)\ge F_S(y)+\frac{(y-x)H-O(1)}{2n_*H+O(1)} .
\]
Use a subsequence realizing $f_+(y)>0$ for the upper limit,
and all sufficiently large heights if $f_-(y)>0$.

We next show that a schedule cannot omit any intermediate
limit. For $k\ge h$ with $k/h\to1$, monotonicity in height
at the common copy count $t_h$, followed by the comparison
at $S_k$ above, gives
\begin{equation}\label{eq:nodrop}
                  a_k(x)\ge a_h(x)-o(1)
                         \qquad(h\to\infty).
\end{equation}
For a schedule in the theorem the normalized rate equals
$a_{h(t)}(x)+o(1)$. Its successive strict record heights
in the index $h(t)$ have ratio tending to one, since
$h(t)\sim(\log_b t)/x$. For any skipped index between two
records, \eqref{eq:nodrop} bounds its value below by the
earlier record value up to $o(1)$ and above by the later
one up to $o(1)$. The record sequence therefore has both
full extreme limits. Its downward jumps tend to zero by
the same inequality. Every value strictly between the two
extremes is approached in successive downward crossings.
This proves \eqref{eq:interval}.

Finally suppose two bases have the same prime divisors.
They have the same $R$ and valuation coordinates. At a
common $t$ use the cutoff $t$ and the whole-graph formula
in \eqref{eq:main}. Passing from a power of one base to a
larger power of the other within a fixed factor retains
every ratio and increases its cost by $O(1)$. Every nonempty
type costs at least $\log t-O(1)$, so the larger-height
optimization is at least the smaller one up to $O(1/\log t)$.
Bracket each height of either base between consecutive powers
of the other and take $t=\lfloor S^x\rfloor$. The comparison
with $a_h(x)$ at the start of the proof gives equality of
the two lower limits and of the two upper limits.
\end{proof}

\begin{corollary}\label{cor:inverse}
Assume $R>0$. For $0<\theta<1$ let $\sigma_\pm$ solve
$f_\pm(\sigma_\pm)=\theta$. For all large $t$ let
$S_\theta(t)$ be the least allowed height with
$H_t(S_\theta(t))/t\ge\theta R$. Then
\[
  \liminf_{t\to\infty}\log_t S_\theta(t)=1/\sigma_+,\qquad
  \limsup_{t\to\infty}\log_t S_\theta(t)=1/\sigma_- .
\]
\end{corollary}
\begin{proof}
The crossings exist and are unique by Theorem~\ref{thm:limits}.
A superpolynomial height suffices and height one fails
eventually. At $b^{\lfloor(\log_b t)/x\rfloor}$ the test
succeeds infinitely often for $x<\sigma_+$ and fails
eventually for $x>\sigma_+$. It succeeds eventually for
$x<\sigma_-$ and fails infinitely often for $x>\sigma_-$.
Now use monotonicity above height one and approach each
crossing from both sides.
\end{proof}

\section{A first-order count at and beyond the transition}
\label{sec:sharp}

We now resolve the range in which the error in \eqref{eq:rate}
can be of the same order as the answer. Let $U$ be a piece.
Consider a spanning tree $T$ of $U$ and orient the edges off
$T$. Use both directions on tree edges of size at least three
and neither direction on binary tree edges. We say that $T$
satisfies the \emph{orientation condition} if the resulting
directed graph is strongly connected for some such orientation.
This holds for a tree with all edge sizes at least three.
If $U$ has three edge-disjoint spanning trees, one may take
one of them for $T$ and strongly orient its bridgeless complement.
A single vertex is allowed.

\begin{theorem}[Uniform asymptotic formula]\label{thm:sharp}
Assign each piece $U$ a pair $(a_U,c_U)$ by the following rules.
\begin{itemize}
\item If a spanning tree satisfies the orientation condition,
take $(n_U,N_U)$.
\item For a simple binary cycle take $(3,4)$, irrespective of
its length.
\item For any remaining piece take the upper bounds $(n_U,N_U)$.
\end{itemize}
Let $(a,c)$ be the lexicographically largest pair and suppose it
is attained by a piece covered by one of the first two rules.
Then
\begin{equation}\label{eq:primeasym}
                    D_G(s)\sim\pi(c s^a).
\end{equation}
If $R>0$, put $Y=S^a$. As $t,S\to\infty$ along any joint
sequence, with $S$ a power of $b$,
\begin{equation}\label{eq:sharp}
 H_t(S)\sim\mathcal F\left(\frac{cY}{\ln Y},
                           \frac{Rt}{\log Y}\right).
\end{equation}
In particular, if $Y/t\to\lambda\in(0,\infty)$ then
\begin{equation}\label{eq:critical}
      \frac{H_t(S)\log t}{t}\longrightarrow
                   \mathcal F(c\lambda/\ln 2,R).
\end{equation}
If $\log_S t\to x\in(0,\infty)$ then $H_t(S)/t\to
R(1-x/a)_+$, also for $R=0$.
\end{theorem}

Every tree $G$ is covered since deleting the binary bridges
leaves trees with larger edge sizes. On an $n$-cycle of binary
edges in base two we have $R=n$, which gives
\eqref{eq:highlight}. The constant four is smaller than the
alphabet product even for a triangle.

\subsection{Reduction to prime witnesses}
For a piece covered by either of the first two rules we will
prove the following statements at every large integer height $s$.
\begin{enumerate}
\item Every prime in $\Pset_U(s)$ is at most $c_U s^{a_U}$.
\item On each compact subinterval of $(0,c_U)$, all but
$o(s^{a_U}/\log s)$ primes $q$ with $q/s^{a_U}$ in that
interval have a realization
\begin{equation}\label{eq:witness}
         (q s^{n_U-a_U},B_q),\qquad
         0<|B_q|\le s,\qquad \gcd(B_q,b)=1.
\end{equation}
\end{enumerate}
For a singleton use $(q,1)$ directly. For the other cases
see Sections~\ref{sec:tree} and~\ref{sec:cycle}.

\begin{proof}[Proof of Theorem~\ref{thm:sharp} from these statements]
The direct bound $N_U s^{n_U}$ suffices for any remaining
piece. The union in \eqref{eq:max} and the prime number theorem
give \eqref{eq:primeasym} by exhausting $(0,c)$ by compact
subintervals. We may discard primes $\le s$ for the lower
bound unless $a=1$, in which case the singleton needs no
exception. If $a=1$ all pieces are singletons and $R=0$.

Assume $R>0$. Write $d=cY/\ln Y$, $k=Rt/\log Y$.
Let $0<\xi<R$. There is a fixed group of $j$ copies supplying
a pure multiplier $b^l$ with $l\log b/j\ge R-\xi$ for all
large heights. Indeed choose $j$ large and
$l=\lfloor jR/\log b\rfloor$, reducing $l$ by one in an equality
case if needed. For a prime power distribute the required
prime powers within the floors in \eqref{eq:R}. Otherwise
use density as for \eqref{eq:group}, since $b^l<N^j$.
In both cases use second entry one.

If $\log Y=O(\log t)$, use
\[
        m=\left\lfloor\frac{(t-j)l}{l+jah}\right\rfloor,
                          \qquad S=b^h ,
\]
copies for witnesses \eqref{eq:witness} on a maximizing piece,
using baseline ratios on their other pieces. Fill the remaining
copies with as many of the groups as possible and use the
baseline elsewhere. The inequality
$l\lfloor(t-m)/j\rfloor\ge mah$ pays every deficit.
The selected primes exceed $S$, so no denominator erases one.
All multisets of $m$ primes among at least $(1-o(1))d$
possibilities give different multipliers, where the last
estimate follows by first fixing the compact subinterval
and then enlarging it. Here $m/k\to l\log b/(jR)$.
For $u,v\to\infty$, Stirling's formula gives
$\log\binom{u+v}{v}\sim\mathcal F(u,v)$ for integer arguments,
since its error is $O(\log(2+\min(u,v)))$. The multiset count,
homogeneity and $\xi\downarrow0$ give the lower bound in
\eqref{eq:sharp}.

For the upper bound pass to a sequence with
$\log Y/\log t\to\alpha\in[0,\infty]$. If $1<\alpha<\infty$,
record the primes up to $t$ in $O(t/\log t)$ bits.
As in Corollary~\ref{cor:eff}, the remaining integer is
at most $Z=2^{Rt+O(t/\log t)}$ and all of its prime factors
are at most $cY$. For $1-1/\alpha<\sigma<1$ the number of
such integers is at most
\[
 Z^\sigma\prod_{p\le cY}(1-p^{-\sigma})^{-1}
       \le Z^\sigma\,2^{O_\sigma(Y^{1-\sigma})}.
\]
Indeed sum $(Z/u)^\sigma$ over admissible integers $u$,
then bound the logarithm of the Euler product by a constant
times the sum of $j^{-\sigma}$ for $2\le j\le cY$.
Since $Y^{1-\sigma}=o(t)$, letting $\sigma$ decrease to the
endpoint gives the upper rate $R(1-1/\alpha)$, the limit of
$\mathcal F(d,k)/t$. For $\alpha=\infty$ both the rate and
$\mathcal F(d,k)/t$ tend to $R$ by Corollary~\ref{cor:eff}
and direct substitution.

For $0\le\alpha\le1$ put $z=\min(Y,t)/(\log Y)^3$, so
$\log z\sim\log Y$. Primes at most $z$ cost
$O(\min(Y,t)\log t/(\log Y)^4)=o(\mathcal F(d,k))$ bits.
Indeed, for $\alpha<1$ one has
$\mathcal F(d,k)\gg d\log t$, and at $\alpha=1$ one has
$\mathcal F(d,k)\gg\min(Y,t)/\log Y$. The remaining primes
have total multiplicity at most $(1+o(1))k$.
To see this, each contributing ratio costs at least
$\log z-O(1)$, and their total cost is at most $Rt$.
By \eqref{eq:weight} the logarithm of the product of their
positive powers is at most $Rt+O(t/\log z)$.
Divide by $\log z$. The number of available primes is at most
$(1+o(1))d$ by \eqref{eq:primeasym}. Counting multisets of
at most that multiplicity gives the upper bound. This
covers every subsequence. The two specializations follow
from homogeneity and direct evaluation.
\end{proof}

\begin{example}[Two zero rates]\label{ex:join}
Let $m>3$ and take a prime $p>3^{m-1}$. In base $p$ join
a ternary path on $m$ vertices to a single $p$-label edge
by a binary bridge. At $S=t^{1/3+o(1)}$ the path alone
has $R=0$ and the edge alone has exponent two, so both
rates vanish. The joined graph has $R=\log p$ and exponent
$m$, hence rate $(1-3/m)\log p$. This can be arbitrarily
close to its capacity as a fraction of that capacity.

For $m=6$ and $p=257$ as in Table~\ref{tab:join}, there
is a small finite illustration. At $S=257$ choose successive
path moduli $128,81,125,49,121,13$ from one end. Their product
is $99\,891\,792\,000$. The recurrence \eqref{eq:digits} below
realizes each prime
\[
        10^7+j,\qquad j\in\{19,79,103,121,139,141,169,189\},
\]
as the first entry with second entry one. Primality here
can be checked by trial division up to $3162$. In $24$ copies
choose four paths with these prime entries and put $S^6$ on
the remaining paths. Each of the $24$ single edges contributes
$S^3$. Since $6\cdot20+3\cdot24=8\cdot24$, the multiplier
is exactly the product of the four chosen primes. This gives
$\binom{11}{4}=330$ distinct multipliers, a lower bound at
this height.
\end{example}

\section{Prime witnesses from a spanning tree}\label{sec:tree}

The main difficulty in \eqref{eq:witness} is to approach the
constant $N_U$ in the trivial height bound. We first give
the integer construction and then the necessary estimate
for differences of products.

\subsection{Two product terms near the height bound}
Let $U$ have $n\ge2$ sites and choose $T$ and the orientation
in Section~\ref{sec:sharp}. Write $w_v$ for the product of
the sizes of the off-tree edges directed out of $v$. Orient the
tree edges arbitrarily for the purpose of naming their ends.
Fix a prime $g$ larger than all edge sizes. On a tree edge of
size $d$ put $u=\lfloor g/d\rfloor$, $r=g-du$. Choose distinct
indices $j,l$, taking $j=2,l=3$ for $d\ge3$. With $\mathbf 1$
the all-one vector, define two pairs of vectors by
\[
 \begin{array}{c|cc}
          &\text{tail}&\text{head}\\ \hline
   C      &\mathbf 1&u\mathbf 1+r e_l\\
   D      &u\mathbf 1-g e_j&\mathbf 1-d e_l
 \end{array}
\]
Their matrix of pairings, with the tail as row index and
head as column index, is $\operatorname{diag}(g,-g)$.
At the tail the $D$ vector is congruent to $u$ times the
$C$ vector modulo $g$. At the head the ratio is $u^{-1}$.

For each site take the products $C_v,D_v$ of the incident
tree-edge functions in the respective rows of the table.
Then $D_v\equiv\omega_v C_v\pmod g$ with
$\prod_v\omega_v\equiv1\pmod g$. Choose integers
\[
             x_v\equiv1,\qquad y_v\equiv\omega_v^{-1}
                                      \pmod g .
\]
The desired zero array after summing the outgoing off-tree
labels at $v$ is
\begin{equation}\label{eq:modes}
                    Z_v=(x_v C_v-y_vD_v)/g .
\end{equation}
It is integral. The actual array is independent of incoming
off-tree labels. To implement $Z_v$ split $(x_v,y_v)$ into
$w_v$ integral pairs congruent in the sense
$x\equiv\omega_v y\bmod g$, all within a fixed distance of
$(x_v,y_v)/w_v$. For example, round both coordinates down
to multiples of $g$ on $w_v-1$ pairs and take the remainder
on the last. Use one pair in \eqref{eq:modes} for each
assignment of the outgoing labels. Consequently for any
fixed $0<\eta<1$ the height bound holds for large $s$ if
\begin{equation}\label{eq:boxes}
 0<x_v<\frac{(1-\eta)g w_v s}{\|C_v\|_\infty},\qquad
 0<y_v<\frac{\eta g w_v s}{2\|D_v\|_\infty}.
\end{equation}

At bit one take a product over the incidences. On each
nonbinary tree edge use $e_1-e_2$ at the tail and
$e_1-e_3$ at the head. Each kills both zero vectors at
the opposite end. On binary tree edges use $e_1$ at
both ends. On an off-tree edge use $e_1-e_2$ at the tail
and $e_1$ at the head. A one at its tail and a zero at
its head therefore give zero, by independence of the
incoming label at the head. The orientation condition now
kills every nonconstant word, and the all-one entry is one.

At zero expand the product of the $Z_v$. Different choices
of row across a tree edge are orthogonal, so only two terms
remain. Since $T$ has $n-1$ edges the result is
\begin{equation}\label{eq:difference}
                 \frac{\prod_v x_v-\prod_v y_v}{g}.
\end{equation}
The supremum of $\prod_v x_v/(gs^n)$ over the real box
\eqref{eq:boxes} is
\[
        (1-\eta)^n\prod_v w_v
                  \prod_{e\in T}\frac{g}{u_e+r_e}.
\]
Each factor $g/(u_e+r_e)$ tends to $d_e$ as $g\to\infty$.
Thus for any compact interval in $(0,N_U)$ one can first
choose $\eta$ small and then $g$ large so that the interval
lies in the interior of the range of \eqref{eq:difference}
divided by $s^n$. The second product can be as small as
needed. Cover this compact interval by finitely many
interiors of ranges from closed subboxes strictly inside
\eqref{eq:boxes} after scaling by $s$. The next lemma
supplies \eqref{eq:witness} on each of them. The upper
prime bound follows directly from $N_U s^n$.

\begin{example}\label{ex:tree}
Use the directed path $0,1,2,3$ with edge sizes $3,2,4$ for
the tree and two additional binary edges $0\to2$, $3\to1$.
The nonbinary tree edges in both directions and these two
arcs make the graph strongly connected. Take $s=32$, $g=7$,
and $(j,l)=(1,2)$ on the binary tree edge. In vertex order use
\[
                x=(407,43,43,85),\qquad y=(4,3,3,8).
\]
With the indicated rounding rule the local entries have
absolute value at most $32$. Formula~\eqref{eq:difference}
gives the prime $9\,137\,981$. Here one can check the entries
directly without the sufficient slack in \eqref{eq:boxes}.
\end{example}

\subsection{Differences of products}
\begin{lemma}\label{lem:difference}
Fix $n\ge2$, a prime $g$ and two boxes $I,J$ formed from
nondegenerate compact intervals in $(0,\infty)^n$. Prescribe
nonzero residues modulo $g$ on each of the $2n$ coordinates,
with the same product of residues on the two boxes.
Write $P(x)=\prod_i x_i$. Let $K$ be a compact interval
in the interior of the range of $(P(x)-P(y))/g$ on $I\times J$.
For some $\eta_0>0$, all but $O(s^{n-\eta_0})$ primes $q$
with $q/s^n\in K$ admit the representation
\[
        P(x)-P(y)=gq,\qquad x\in sI,\quad y\in sJ
\]
by integer points in the prescribed classes.
\end{lemma}

\begin{proof}
We give the circle method argument for this residue condition,
using the standard major and minor arc decomposition \cite{vaughan}.
Put $X=s^n$, $Q=\lfloor s^{1/12}\rfloor$ and
$e(\alpha)=\exp(2\pi i\alpha)$. Write
\[
   F_I(\alpha)=\sum_{x\in sI}^{*}e(\alpha P(x)),
   \qquad V_I(\gamma)=\int_I e(\gamma P(u))\,du
\]
with the star imposing the residue conditions. Define
$F_J,V_J$ similarly. The representation count is the integral
of $F_I\overline{F_J}e(-gq\alpha)$ over the circle.

\smallskip\noindent
\emph{Small denominators.}
On the disjoint intervals $|\alpha-h/d|\le2Q/X$ about
reduced fractions with $d\le Q$, summing on residue grids
modulo $\operatorname{lcm}(g,d)$ gives
\[
 F_I(h/d+\theta)=g^{-n}X K_I(h,d)V_I(\theta X)
                           +O(XQ^2/s).
\]
Here $K_I$ is the average of $e(hP(x)/d)$ on the allowed
residue classes modulo the least common multiple.
After scaling by $s$ the grid mesh is $O_g(Q/s)$ and
the integrand has first derivatives $O_I(Q)$, giving the
stated error including the boundary cells.

For $(v,g)=1$ let $\kappa(v)$ be the probability that $v$
divides the product of $n-1$ independent uniform residues
modulo $v$. If $d=v$, averaging in the last coordinate gives
$K_I=K_J=\kappa(v)$. If $d=gv$, the Chinese remainder
theorem gives the same factors times a common phase of
absolute value one, since the prescribed products agree
modulo $g$. If $g^2\mid d$, the average vanishes: at the
$g$-power part the product is uniform among lifts of a
specified unit modulo $g$.

For primes $q>Q$ the sum of $e(-gqh/d)$ over reduced $h$
is $\mu(v)$ at $d=v$ and $(g-1)\mu(v)$ at $d=gv$, where
$\mu$ is the M\"obius function. This follows by inclusion
and exclusion at $v$ and the Chinese remainder theorem.
Consequently the sum of the local coefficients tends to
\[
                g\prod_{p\ne g}(1-\kappa(p)^2)>0 .
\]
Indeed $\kappa$ is multiplicative and
$\kappa(p)=1-(1-1/p)^{n-1}<1$ is $O_n(1/p)$.
The total error from the grid approximations is
$O(XQ^5/s)=o(X)$ since the total length is $O(Q^3/X)$.

After division by $X$, the remaining integral factor, apart
from $g^{-2n}$, is
\[
         \int_{-2Q}^{2Q}V_I(\gamma)\overline{V_J(\gamma)}
                       e(-gq\gamma/X)\,d\gamma .
\]
Integrating in the last variable gives
$|V_I|+|V_J|\ll(1+|\gamma|)^{-1}$, so the tails are uniformly
$o(1)$. By Fourier inversion the full integral is the
density of the difference of products of Lebesgue measure
on the two boxes at $gq/X$. Each product has a bounded
density positive on the interior of its interval, by fixing
all but one variable and changing variables in that coordinate.
Their difference has a continuous density strictly positive
on the interior of its range. Compactness now gives a main
contribution at least $c_K X$.

\smallskip\noindent
\emph{Other frequencies.}
Write $M=s$, $L=s^{n-1}$. Grouping by the first variable
and the product of the others gives
\[
 F_I(\alpha)=\sum_{a\ll M,\ v\ll L} A_a B_v\,e(\alpha av),
 \qquad |A_a|\le1,\quad |B_v|\ll_\epsilon s^\epsilon .
\]
We use the elementary fixed-order divisor bound: at $p^j$
the number of ordered factorizations into $l$ factors is
$\binom{j+l-1}{l-1}\le l^j$. For large primes this is at
most $p^{\epsilon j}$, and for each smaller prime the
polynomial in $j$ gives the same estimate up to a constant.
We may take $\epsilon$ arbitrarily small.

Outside the chosen intervals, Dirichlet approximation with
denominator bound $\lfloor X/Q\rfloor$ gives a reduced $h/d$
with $Q<d\le X/Q$ and $|\alpha-h/d|\le d^{-2}$.
Cauchy--Schwarz in $a$, expansion in differences of $v$
and the geometric sum bound give
\begin{align*}
 |F_I(\alpha)|^2
 &\ll_\epsilon s^\epsilon X
   \left(M+\sum_{1\le j\ll L}
               \min(M,\|\alpha j\|_{\mathbb R/\Z}^{-1})\right)\\
 &\ll_\epsilon s^\epsilon X
    \left(M+(L/d+1)(M+d\log(2d))\right)
       \ll_\epsilon s^\epsilon X^2/Q .
\end{align*}
In blocks of at most $d/2$ consecutive indices the fractional
parts are separated by $1/(2d)$, proving the middle bound.
In the last one use $M,L\ge s$ and absorb a logarithm by
choosing the preceding $\epsilon$ smaller. Orthogonality
and the divisor bound also give
$\int_0^1 |F_J|^2\ll_\epsilon Xs^\epsilon$.

If $R_q$ is the contribution outside the chosen intervals,
Bessel's inequality at the distinct frequencies $gq$ yields
\[
           \sum_q |R_q|^2\ll_\epsilon X^3s^\epsilon/Q .
\]
A missing prime above $Q$ requires $|R_q|\ge c_K X$.
Taking $\epsilon=1/24$ in the preceding display and adding the primes
up to $Q$ proves the lemma.
\end{proof}

\section{The constant four on binary cycles}\label{sec:cycle}

\subsection{An upper bound including triangles}
Write the contraction as the trace of a product of two-by-two
matrices. Consider two adjacent invertible zero slices $A,B$
and their one slices $A',B'$. Put $X=A^{-1}A'$ and
$Y=B'B^{-1}$. The four products are $ATB$ with
$T=I,X,Y,XY$. If $K_i$ is $B$ times the complementary
constant product at bit $i$ times $A$, then
$T\mapsto\operatorname{tr}(TK_1)$ selects $XY$, vanishing
on $I,X,Y$. Whenever this selection holds over a field the
four matrices are independent. Indeed if $I,X,Y$ are dependent,
Cayley--Hamilton puts $XY$ in their span, and the last matrix
is separated by the functional.

On a cycle of length at least four work over $\Q$.
Every nonconstant product on the complementary path is
zero by nondegeneracy of the trace pairing. Split the path
into two nonempty intervals with constant products $C_0,C_1$
and $D_0,D_1$. We have $C_0D_1=C_1D_0=0$ and
$C_0D_0,C_1D_1\ne0$. Hence $K_1$ has rank one, say
$K_1=pq^{\mathsf T}$. But $p,Xp,Yp$ then lie on the line
$\ker q^{\mathsf T}$, so $XYp$ lies there too.
This contradicts the selection of $XY$.

For a triangle suppose a prime $q>4s^3$ survives in the
reduced numerator. The zero entry is at most $8s^3$ in
absolute value, so the one entry is nonzero modulo $q$.
Any two invertible zero slices over $\Q$ remain invertible
modulo $q$, since their determinants have magnitude at most
$2s^2$. The same basis argument works over the field of
order $q$. Now $\operatorname{tr}(TK_0)$ vanishes on the
entire basis, including $I$, so $K_0=0$ modulo $q$.
This would make the remaining single zero slice vanish
modulo $q$, impossible by its height and the nonzero
integer zero entry.

In both cases, if such a prime exists, all invertible zero
slices are isolated. Write each remaining zero slice as an
integral column times an integral row by choosing a primitive
column direction. The product of the two maximum norms is at
most $s$. The zero trace factors into scalar pairings between
successive rank-one matrices with at most one intervening
matrix. Each factor has absolute value at most $4s^3$.
This contradiction proves the upper bound.

\subsection{A quadratic form with two prescribed residues}
Choose three consecutive vertices. On the complementary path,
including the two endpoints of the triple, impose equality,
with factors $(s,1)$ at the interior vertices of that path.
At the two endpoints use $(x,y)$ at zero, and respectively
$(1,0)$ and $(B,-A)$ at one. Put at the middle site
\[
    M_0=\begin{pmatrix}A&B\\ C&D\end{pmatrix},\qquad
    M_1=\begin{pmatrix}0&1\\ -1&0\end{pmatrix}.
\]
The remaining mixed entries vanish by skew symmetry and
$AB-BA=0$. The two entries on the whole cycle of length $n$ are
\begin{equation}\label{eq:cyclepair}
      s^{n-3}\big(Ax^2+(B+C)xy+Dy^2\big),\qquad -A .
\end{equation}
For example, at $s=64$ take $(x,y)=(61,59)$ and
$(A,B,C,D)=(63,64,63,63)$. The quadratic form is the prime
$910799$, and $A$ is odd.

Fix $\lambda\in(0,4)$. Choose two disjoint open intervals
inside $(1/2,1)$ sufficiently close to one, the first below
the second. Take primes $x,y$ in $s$ times those respective
intervals. Require $A,D$ to be in $s$ times a sufficiently
small interval around $\lambda/4$ inside $(0,1)$, and
$A\equiv1\pmod b$. For $q/s^3$ sufficiently close to
$\lambda$ we have
\[
                  0<\frac{q-Ax^2-Dy^2}{xy}<2s
\]
by continuity, since the limiting value after division by
$s$ at $x/s=y/s=1$ is $\lambda/2$. To choose
$B,C\in[0,s]\cap\Z$ it suffices to arrange
\begin{equation}\label{eq:congruences}
            D\equiv qy^{-2}\pmod x,\qquad
            A\equiv qx^{-2}\pmod y .
\end{equation}
We show that these choices are possible for all but
$O(s^2\log^3 s)$ integers $q$ in the indicated interval.
The constants may depend on the intervals and the base.

Fix one such prime $x$ and let $\mathcal Y$ be all primes
in the second interval after scaling. By the prime number
theorem $L=|\mathcal Y|\asymp s/\log s$. Let $I$ denote the residues
of the allowed integers $D$ modulo $x$. The interval has
length less than $x$.
For a residue $r$ modulo $x$ let
$Z_r=\sum_{y\in\mathcal Y}\mathbf1_I(ry^{-2}\bmod x)$.
Its mean is $L|I|/x\gg L$. The normalized Fourier
coefficients of the interval indicator have sum of absolute
values $O(\log x)$ by the geometric series bound.
For each nonzero frequency $h$, orthogonality gives
\[
 \frac1x\sum_{r\bmod x}
       \left|\sum_{y\in\mathcal Y}e(hry^{-2}/x)\right|^2
                \le 2L ,
\]
since each inverse square has at most two preimages and
the $y$ are distinct modulo $x$. The triangle inequality in
$L^2$ bounds the variance of $Z_r$ by $O(L\log^2 s)$.
Thus all but $O(\log^3s)$ residues allow $\gg L$ choices of
$y$ in the first congruence.

For one of these good residues write $q=r+xv$.
Use the corresponding set of $\gg L$ primes $y$. The allowed
values of $A$ give $\gg s$ distinct residues modulo each $y$,
as the interval has length less than $y$ and $b$ is fixed.
For each $y$ expand the indicator of the second congruence
as a function of $v$ into a Fourier series modulo $y$.
The sum of the constant terms is $\gg L$. The sum of squares
of the nonconstant coefficients is at most $L$ by Parseval.
Their frequencies are distinct nonzero fractions with prime
denominators $y$, since multiplication by $x^{-1}$ permutes
the nonzero residues modulo $y$. They are separated by at
least $s^{-2}$ on the circle.

For coefficients $a_\xi$ at these frequencies,
\[
  \sum_{0\le v\le 8s^2}
          \left|\sum_\xi a_\xi e(\xi v)\right|^2
            \ll s^2\log s\sum_\xi |a_\xi|^2 .
\]
Indeed after expansion the absolute row sum of geometric
series is $O(s^2\log s)$ by separation and the harmonic sum.
Use $2|a_\xi a_{\xi'}|\le |a_\xi|^2+|a_{\xi'}|^2$.
Here $e(u)=\exp(2\pi i u)$. Thus at most
$O(s^2\log s/L)=O(s\log^2s)$ values of $v$ lose all choices
of $y$ for this $r$. The range covers the positive targets
below $4s^3$. Summing over good residues and adding the bad
ones proves the stated exception bound.

A finite covering of each compact subinterval of $(0,4)$
now proves \eqref{eq:witness} on all binary cycles. The
congruence on $A$ guarantees that the second entry does not
consume any prime dividing the base.

\subsection{A finite construction for the example}\label{sec:digits}
For completeness we give the elementary recurrence used in
Example~\ref{ex:join}. It does not use the prime density
argument. Root a tree whose edges have size at least three.
Choose pairwise coprime integers $2\le B_v\le s/2$ and let
$M_v$ be their product on the subtree rooted at $v$. Given
$0\le a_v<M_v$ with children $i=1,\ldots,k$, put
$D=\prod_i M_i$. The unique residues $0\le a_i<M_i$ satisfying
$a_iD/M_i\equiv a_v\pmod{M_i}$ give
\begin{equation}\label{eq:digits}
           a_v=z_vD+\sum_i a_iD/M_i,\qquad -k\le z_v<B_v.
\end{equation}
Compute the residues from the prescribed root value down.
The child message at bit zero is $(M_i,a_i,M_i)$. Extract
its two different coordinates using $\lambda=(0,0,1)$
and $\xi=(1,1,-1)$. At $v$ give the first and third parent
labels the row $B_v\prod_i\lambda(j_i)$ on the child labels,
and the second label, or the root, the row
\[
       z_v\prod_i\lambda(j_i)+\sum_i\xi(j_i)\prod_{r\ne i}\lambda(j_r).
\]
This gives the recursion with entries bounded by $s$ when
$s\ge2k$ at every site. At one use \eqref{eq:one} with the
first vector at the child. Both selectors kill this vector
and the two repeated entries at the child ensure vanishing
for the other unequal-bit pairing. Pad by zeros as needed.
The root pair is $(a_{\rm root},1)$ for positive targets.

\section{Bounding the edge sizes}\label{sec:cap}

For a fixed number of vertices only finitely many edge sizes
are needed to distinguish the exponents \eqref{eq:rho}, even
though the capacity in \eqref{eq:R} can be arbitrarily large.

\begin{theorem}\label{thm:cap}
For $n\ge2$ set
\[
        B_0=2,\qquad B_{i+1}=4(B_i-1)^{\lfloor n^2/4\rfloor}.
\]
Replace $d_e$ by $\min(d_e,B_{n-1})$ on every edge of $G$,
obtaining $G'$. For a constant integer $c$ depending on $G$,
\begin{equation}\label{eq:clip}
       \Rat_{G'}(s)\subseteq\Rat_G(s)\subseteq\Rat_{G'}(cs)
                       \qquad(s\ge1).
\end{equation}
Both exponents $\rho_\pm$ are unchanged. If $R,R'>0$, both
normalized functions $f_\pm$ are unchanged as well.
\end{theorem}

\begin{proof}
For a connected vertex set $K$ put
$m_K=\prod_{e\in\partial K}d_e$, where $\partial K$ is the
set of edges with exactly one endpoint in $K$. Suppose we
have a partition into connected sets, each nonsingleton
having a spanning tree with at least $4m_K$ labels per edge.
Replace each $K$ by a vertex allowed arbitrary integer arrays
bounded by $s^{|K|}$, removing internal edges and keeping
all boundary labels. Denote the resulting graph with these
bounds by $\bar G$. For some fixed $c_1$,
\begin{equation}\label{eq:collapse}
 \Rat_G(s)\subseteq\Rat_{\bar G}(c_1s),\qquad
 \Rat_{\bar G}(s)\subseteq\Rat_G(c_1s).
\end{equation}
For the first inclusion contract each set internally at its
two constant words. Its entries are at most a constant times
$s^{|K|}$ by summation. A nonconstant word on the quotient
lifts to a nonconstant word, and both constant entries are
preserved.

For the reverse inclusion, on every tree edge in $K$ send
a proposed bit, one of the $m_K$ possible boundary
configurations, and a binary index. This requires
$4m_K$ labels. At each vertex require the proposed bits and
configurations to agree, the bit to equal the physical bit
and the configuration to agree with the incident boundary
labels. Fix other internal edges to one label. A mixed word
on $K$ vanishes, and for each constant word and boundary
assignment the proposal is unique.

For this fixed proposal the binary index on each tree edge
implements \eqref{eq:digits} using child messages $(M_i,a_i)$
and the two coordinate selectors in place of $\lambda,\xi$.
The same recursion applies independently for every proposal.
The local bound $c_1s$ gives $M_{\rm root}>s^{|K|}$ for a
sufficiently large fixed $c_1$. A negative target is obtained
by negating the root row, and zero by a zero row. Thus every
entry of the quotient array can be prescribed. This proves
\eqref{eq:collapse}.

For $i=0,\ldots,n-1$ partition the vertices into the components
of the edges of size at least $B_i$. The first partition has
one part. If all refinements are strict the last partition
has only singletons, so no edge is changed. Otherwise two
successive partitions at $i,i+1$ agree. For each common part
$K$ its boundary edges all have size at most $B_i-1$, and
there are at most $|K|(n-|K|)\le\lfloor n^2/4\rfloor$ such
edges by simplicity. Hence $4m_K\le B_{i+1}$. An internal
spanning tree at level $i+1$ still satisfies this bound
after the replacement. The two graphs have the same quotient.
Applying \eqref{eq:collapse} twice gives the second inclusion
in \eqref{eq:clip}. The first follows by ignoring extra labels.

The prime support inclusions at heights differing by a constant
factor preserve both exponents. For the normalized rates use cutoff $t$ and choose
a fixed $j$ with $b^j\ge c$. An active law on $G$ at height $S$
persists on $G'$ at height $b^j S$ with identical words up to dummy symbols
for the cutoff $t$. The change in cost is the constant
$R'-R+nj\log b$. By \eqref{eq:weight} this changes the
value for that family by $O(1/\log t)$. The other inclusion
gives the reverse comparison at equal heights. Apply the
whole-graph formula in Corollary~\ref{cor:eff} and the schedule
independence in Theorem~\ref{thm:limits}, since multiplication
by $b^j$ preserves the height exponent.
\end{proof}

\section{Further questions}\label{sec:questions}

\begin{question}
At $p/\rho^D\to c\in(0,\infty)$ and
$\rho_d/\rho\to b\in(0,1]$, what are the limiting optimal
risk and list overlap in Theorem~\ref{thm:largest}?
\end{question}
Outside the range of Theorem~\ref{thm:localrisk},
Theorem~\ref{thm:criticalmix} determines when the risk stays
below one and gives the optimal overlap for short lists.
For $b=1$, can the two bounds in Theorem~\ref{thm:peeling}
be brought together? In particular, it is unclear whether
peeling loses information in this regime.

\begin{question}
For a prescribed size with several larger sizes present,
what are the sharp conditions for vanishing normalized
symmetric difference?
\end{question}
Corollary~\ref{cor:second} uses deletion at a single size.
Successive deletions may leave partially erased cliques from
other layers. The insertion criterion applies to each
independent source before such erasures.

\begin{question}
Can the $O(mk\log(2k))$ loss in Theorem~\ref{thm:independent}
be replaced by $O(mk)$ uniformly in $k$?
\end{question}
The degree example requires a loss of order $mk$ even for
zero-one vectors. The present upper bound pays for possible
partitions of the positions and, for general vectors, for
recovering column labels after merging equal symbols.
Proposition~\ref{prop:paired} shows that a better bound
would have to address the loss in the projection estimate.

Theorem~\ref{thm:cap} permits a reduction to bounded edge
sizes for the next two questions. The largest multiplier
and even positivity of $R$ can change under the reduction.

\begin{question}
For every fixed graph with fixed edge sizes, does
$\log D_G(s)/\log s$ converge? If it does, can one determine
its limit by a finite procedure on the graph and the edge
sizes alone?
\end{question}

\begin{question}
If $\rho_-=\rho_+=a$ and $R>0$, must
$f_-(x)=f_+(x)=(1-x/a)_+$ for all $x>0$?
\end{question}

The upper bound in the last question follows from
\eqref{eq:bounds}. In \eqref{eq:witness} each prime can be
used at a cost comparable to its logarithm. A general network
may instead supply several primes at once. The distribution
of their projections enters \eqref{eq:lambda}.

\section*{Finite checks}
The file \texttt{anc/checks.py} uses the Python standard
library. It checks the graph parameters, the alternating
cycles, the Poisson moment and entropy identities, and the
path second moment on finite instances. It reproduces the interval in Example~\ref{ex:treeprob}
and tests the peeling bounds, the sampling estimates,
the greedy algorithm, the cancellation bound, posterior
probabilities and the projection thresholds. It also
contracts small tensor networks, tests the two product
terms in \eqref{eq:difference} and the congruences in
\eqref{eq:congruences}, and verifies the counts $253$ and $330$ in
Examples~\ref{ex:39} and~\ref{ex:join}. Its output is in \texttt{anc/checks.log}.

\section*{Use of artificial intelligence}
OpenAI Codex was used extensively in developing the arguments,
writing and revising the manuscript, identifying references,
checking citation details and implementing the finite checks. This includes the
insertion argument, the recovery and critical tree arguments, and
the entropy bounds. The counting algorithm used the same tools. The tensor constructions, growth bounds
and analytic estimates also used this assistance. No theorem
depends on a computer enumeration. The author assumes responsibility
for the contents of this manuscript.

\end{document}